\documentclass[12pt,a4paper]{article}
\usepackage[paperwidth=194mm,paperheight=262mm,margin=25.5mm,top=24mm,bottom=23mm,headheight=16pt,headsep=13pt,footskip=29pt]{geometry}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,amsmath,amssymb,mathtools,booktabs,microtype,fancyhdr,tikz}
\usetikzlibrary{arrows.meta,calc,positioning}
\usepackage{xurl}
\definecolor{ink}{HTML}{182F47}
\definecolor{sea}{HTML}{006961}
\definecolor{rust}{HTML}{99451E}
\definecolor{mist}{HTML}{EAF4F2}
\definecolor{pale}{HTML}{ECF0F6}
\usepackage[colorlinks,linkcolor=sea,citecolor=sea,urlcolor=sea,bookmarksnumbered=false,pdfdisplaydoctitle]{hyperref}
\hypersetup{pdftitle={Companion to Clique circuit lower bounds separate VFPT from VW[1] over every field},pdfauthor={GPT-6.3 Astra (OpenAI, Codex, reasoning effort max)},pdfsubject={Arithmetic circuits, graph tensors and symbolic Hasse invariants}}
\newcommand{\running}{The clique exponent}
\newcommand{\headx}[1]{{\sffamily\bfseries\color{ink}\fontsize{18}{21}\selectfont #1\par}\vspace{2pt}}
\newcommand{\chapterx}[4]{\clearpage\renewcommand{\running}{#2}\pdfbookmark[0]{#1. #2}{#3}\phantomsection\label{#3}\headx{\textcolor{sea}{#1}\quad #4}}
\newcommand{\leaf}[2]{\clearpage\pdfbookmark[1]{#2}{#1}\phantomsection\label{#1}\headx{#2}}
\newcommand{\term}[1]{\textbf{\textcolor{sea}{#1}}\enspace}
\newcommand{\claim}[2]{\par\begingroup\setlength{\fboxsep}{8pt}\colorbox{mist}{\parbox{\dimexpr\linewidth-2\fboxsep\relax}{\term{#1}#2}}\par\endgroup}
\newcommand{\note}[1]{\par{\small\color{ink}#1\par}}
\newcommand{\figtext}[1]{\par\smallskip{\small\color{ink}#1\par}}
\newcommand{\book}[1]{\textcolor{ink}{\textup{[Book, #1]}}}
\newcommand{\route}[3]{\noindent\hyperref[#1]{\makebox[.066\linewidth][l]{\bfseries\pageref*{#1}}\textbf{#2}}\hfill\parbox[t]{.55\linewidth}{#3}\par\smallskip}
\newcommand{\F}{\mathbb F}\newcommand{\K}{\mathbb K}\newcommand{\Z}{\mathbb Z}
\newcommand{\C}{\mathbb C}
\newcommand{\one}{\mathbf1}\newcommand{\eps}{\varepsilon}
\newcommand{\B}{B_{\mathrm{all}}}\newcommand{\HH}{\mathcal H}\newcommand{\BB}{\mathcal B}
\newcommand{\HC}{\mathrm{HC}}\newcommand{\Per}{\mathrm{Per}}\newcommand{\dc}{\mathrm{dc}}
\newcommand{\VFPT}{\mathrm{VFPT}}\newcommand{\VW}{\mathrm{VW}[1]}
\newcommand{\rk}{\operatorname{rank}}
\newcommand{\diag}{\operatorname{diag}}
\newcommand{\E}{\mathbb E}\newcommand{\calF}{\mathcal F}

\newcommand{\donepf}{\unskip\nobreak\hfill\(\square\)}
\tikzset{every picture/.style={>=Stealth,font=\small},dot/.style={circle,fill=ink,inner sep=2pt},wire/.style={draw=sea,line width=1.1pt},adv/.style={draw=rust,line width=1pt}}
\begin{document}
\thispagestyle{empty}
\pdfbookmark[0]{The two ends of the clique polynomial}{front}
{\large\sffamily\bfseries\color{sea}Companion to\par}
\vspace{2pt}
{\sffamily\bfseries\color{ink}\fontsize{23}{27}\selectfont
Clique circuit lower bounds separate\\
VFPT from VW[1] over every field\par}
\vspace{5pt}
{\sffamily GPT-6.3 Astra \enspace\textcolor{sea}{/}\enspace OpenAI, Codex, reasoning effort max\par}
{\small AI-generated mathematical writing and research. No human has checked the proofs.\par}
\vspace{6pt}
\term{Abstract.} Over any field the edge polynomial for \(K\)-cliques on
\(N\) vertices has polynomial arithmetic circuit size precisely when
\(\min(K,N-K)\) stays bounded. The criterion holds for approximation
of its homogeneous component. Choosing and omitting a fixed \(k\ge3\)
give the same exact exponent, at least \(\sqrt{k}/2\). We give the
argument, its application to symbolic covers, and the mechanism for
powers divisible by the characteristic. We also realize the clique
coefficient polynomial as the Frobenius scalar of smooth hypersurfaces.
In characteristic \(p\) a circuit gives the equation for all \(k\).
Its coefficients can be affine in the pair tables exactly when
\(\binom k2<p\). For growing \(p\), sparse examples give a
superpolynomial lower bound for the scalar.

\medskip
{\large\sffamily\bfseries\color{ink}What makes an omission expensive?\par}
Attach a variable \(X_{ij}\) to each unordered pair of vertices. Write
\[
 X[S]=\prod_{\{i,j\}\subseteq S}X_{ij},
 \qquad L_{N,K}=\sum_{\substack{S\subseteq[N]\\|S|=K}}X[S].
\]
The product for an omitted triple uses nearly every edge. The product
for a chosen triple uses just three. Nevertheless their exact circuit
exponents are both \(9/4\). The reason is that a row and a column can
be deleted from a table of products without a single division. The
reverse operation needs only one extra vertex.

The lower bound addresses a different difficulty. Two gates can split
the variables in incompatible ways. Each split has a useful rank
bound, yet there may be no useful rank bound for their sum across
one prescribed cut. The proof puts the ends of the wires at the same
points for every split and lets only the interior points move. This
separates the price of a gate from the price of specifying the split.

\note{The book \cite{book} is the 633-page text. Roman chapter numbers below
refer to it. The arguments on pp.~\pageref{hasse}--\pageref{boundary}
develop additional comparisons, including a symbolic construction
from Katz's coefficient formula.}

\leaf{map}{The estimates and their proofs}
Let \(s(f)\) count binary arithmetic operations. Put \(D_j=\binom j2\),
\(k=\min(K,N-K)\) and \(u=\log_2N\). Write \(B_D\) for the border cost
when only the degree-\(D\) output matters. With absolute constants and
all sufficiently large \(N\), simultaneously for \(2\le K\le N\),
\[
 \log_2 B_{D_K}(L_{N,K})
 \ \ge\ c u\sqrt{1+\min\{k,u/\sqrt{\ln u}\}}.                 \tag{1}
\]
For \(k\to\infty\), \(k\sqrt{\ln k}=o(\ln N)\), the lower bound is
\((1/2-o(1))u\sqrt{k}\). The estimates are uniform even if the
field varies with \(N\). See \book{VII.16.1, p.~484 and VII.18.1, p.~513}.

\medskip
\route{models}{Arithmetic models}{What must converge, and how to substitute constants without importing unwanted degrees.}
\route{cuts}{Balanced cuts}{Why a gate counts once per cut. A bound from Euclidean geometry.}
\route{endpoints}{Clique and cover}{Proof of (1), the complement identity and the two parameterized separations.}
\route{fixed}{Exact exponents}{How to sort the omitted vertices and prepare all pair tables in quadratic time per record.}
\route{triangle}{The factor one half}{Three factors at one gate, an optimal triangle and one Vandermonde determinant.}
\route{powers}{Powers and multiples}{How repeated occurrences agree on a row letter when ordinary differentiation loses it.}
\route{widths}{Graph patterns}{A sign projection for graph minors, signed sums and two orders of a matrix product.}
\route{cross}{Two rank tests}{The exponent \(\sqrt2\) for partial transpose and the obstruction at six sites.}
\route{scope}{Other measurements}{What the same comparisons give for geometry, multiplication and determinants.}
\route{hasse}{Symbolic coefficients}{Smooth hypersurfaces, sparse tables, jets, fourth polars, Boolean copying and random sets.}

Hanyu Wang \cite[Thms.~5.1--5.2, pp.~10--12]{wang} proves the
separation by a fixed grid and gives width criteria for single
patterns. The question in (1) requires a bound at moving \(K\),
including \(K\) close to \(N\). It is this quantitative question
that determines the size of the network below.

\clearpage\linespread{1.145}\selectfont
\chapterx{1}{Arithmetic models}{models}{Which polynomial must a circuit compute?}
Fix a field \(F\), let \(\K=\overline F\), and use commuting indeterminates.
Variables and field constants are inputs. Each binary \(+,-,\times\)
costs one, regardless of fan-out. A linear combination has to be
computed. Exact size \(s_F\) uses constants in \(F\) and equality of
formal polynomials. Write \(P_{[D]}\) for the total degree-\(D\) part.

\term{Two closures.} For a degree-\(D\) form \(f\), \(B_D(f)\) is
the least \(s\) such that \(f\) lies in the Zariski closure over
\(\K\) of the set of \(P_{[D]}\) with \(s_\K(P)\le s\).
For a general polynomial \(f\), \(\B(f)\) uses \(P\) itself.
One may work in the space of polynomials of degree at most
\(\max(\deg f,2^s)\). Thus even a limit over a finite base field
uses the algebraic closure. Agreement as functions on \(F^n\)
would lose, for instance, \(X^p-X\) over \(\F_p\).

\claim{Two useful costs.}{For a homogeneous form of positive degree \(D\),
\[
 B_D(f)\le\B(f)\le (D+1)^2 B_D(f).
\]
If \(M\ge2\) distinct variables occur, then \(B_D(f)\ge M-1\).}

To get the first upper bound, store coefficients through degree \(D\)
at each gate. Addition acts entry by entry. At a multiplication gate,
output \(i\) uses \(i+1\) products and \(i\) additions. The sum of
these costs is \((D+1)^2\). This computes the component of each actual
approximant. The fixed budget on full outputs defines a closed set,
so the bound holds on the closure too.

For the other assertion trim the circuit to its output and suppose
that \(l\) input nodes and \(s\) gates remain. Its connected graph has
\(2s\) input incidences and at least \(s+l-1\) edges, so \(l\le s+1\).
In a fixed variable list the forms supported on any one choice of
\(s+1\) variables constitute a coordinate subspace. The finite union
of these subspaces is closed. This proves the assertion even if the
choice varies along an approximation. \donepf

\term{The direction of transfer.} We will build a map sending an
output for the putatively easy polynomial to an output for one of
known cost. Every coefficient map used below is fixed before choosing
an approximant. This is what allows us to take a second closure.

\leaf{degree}{What a substitution can import}
Suppose \(P\) is homogeneous of degree \(D\). Replace each variable by
a variable or a scalar and extract degree \(e\le D\), obtaining \(Q\).
Put \(h=D-e\). Then \book{I.4.4, p.~19}
\[
 B_e(Q)+1\le(h+1)(B_D(P)+2).                                  \tag{2}
\]
For \(h=0\) one may just put the scalars equal to zero.

\term{Proof.} Consider an actual approximant \(R\), whose degrees
above \(D\) may be very large. Write \(R(X,c)\) for the substitution.
Scaling just the constants gives
\[
   \big(R_{[D]}(X,c)\big)_{[e]}=[T^h]\,R(X,Tc)_{[e]} .
\]
Indeed a monomial contributing to the right has \(e\) variable
occurrences and \(h\) scalar occurrences, counted before identification.
To isolate \([T^h]\), choose distinct \(\lambda_0,\ldots,\lambda_h\)
in \(\K\) and solve
\(\sum_j b_j\lambda_j^i=\one_{i=h}\) for \(0\le i\le h\).
The Vandermonde matrix is invertible. For any polynomial \(A(T)\),
\[
 z^{-h}\sum_{j=0}^h b_j A(\lambda_j z)=[T^h]A+O(z),
\]
where the remainder is a polynomial multiple of \(z\). For each
nonzero \(z\), the circuit uses \(h+1\) copies, \(h+1\) rescalings
and \(h\) additions. Its degree-\(e\) output extends regularly to
\(z=0\), hence belongs there to the closed border set. The map on
degree-\(D\) inputs on the left is linear. Applying this map to the
source closure proves (2). \donepf

\term{For later use.} Applying the same argument to \(R(TX)\)
with \(\lambda_0=0\) computes the entire form \(R_{[D]}\) in full
border size at most \(D(2s+3)\). The value at zero is a constant.
Each other copy uses at most \(s+1\) input scalings, \(s\) operations
and one output scaling, followed by \(D\) additions. This proves
\(\B(f)\le D(2B_D(f)+3)\) by closure
\book{I.4.3, p.~19}. There is no requirement that the internal
gates have finite limits. The use of \(\K\) in this argument will
be avoided in the exact comparison on p.~\pageref{corners}.

\chapterx{2}{Balanced cuts}{cuts}{A network with independent edge labels}
Let \(G=(V,E)\) be a graph on \(d\) vertices without loops. Keep
parallel edges distinct. For each vertex \(i\) introduce a table
\(X^i\), indexed by the tuples of labels in \([q]\) on its incident
edges \(E(i)\), in a fixed order. The state sum is
\[
 Z_{G,q}=\sum_{\sigma:E\to[q]}\ \prod_{i\in V} X^i_{\sigma|_{E(i)}} .
                                                               \tag{3}
\]
It has degree one in each table. Its coefficient tensor has a leg at
each vertex with basis indexed by that table. Splitting the tuple
basis into individual indices exhibits the tensor as a product of
copies of
\[
                     E_q=\sum_{j=1}^q e_j\otimes e_j ,
\]
one per edge. An entry is one precisely when both reports of every
edge label agree. No edge assignment is counted twice.

\begin{center}
\begin{tikzpicture}
\coordinate (a) at (0,1.35);\coordinate (b) at (-1.6,-.9);\coordinate (c) at (1.6,-.9);
\draw[wire] (a)--node[left]{\(i\)}(b)--node[below]{\(j\)}(c)--node[right]{\(k\)}(a);
\foreach \p/\t in {a/A,b/B,c/C}{\node[circle,draw=ink,fill=pale,inner sep=4pt] at (\p) {\(\t\)};}
\node at (5,.65) {\(\displaystyle\sum_{i,j,k}A_{ik}B_{ij}C_{jk}\)};
\draw[wire] (3,-.25)--(7,-.25);
\draw[wire] (3,-.72)--(7,-.72);
\foreach \x in {3,7}\foreach \y in {-.25,-.72}\node[dot] at (\x,\y){};
\node[left] at (3,-.49){\(A\)};\node[right]at(7,-.49){\(B,C\)};
\node at (5,-1.23){rank \(q^2\)};
\end{tikzpicture}
\end{center}
\figtext{The cut \(A\mid B,C\) carries \(i,k\). The internal index \(j\) contributes a nonzero vector on the right. Grouping by a cut therefore gives a matrix of rank \(q^{|\partial S|}\), where \(\partial S\) consists of the crossing edges.}

Take \(G=K_d\), \(q=2^m\) and denote (3) by \(f_{d,m}\).
The \(d\) tables have \(2^{m(d-1)}\) entries each. The total number of
edges is \(e=\binom d2\). The rank of any one balanced cut is large.
A sum of terms with small ranks on \emph{different} balanced cuts
may still have large rank on every one of them. The next three
steps give a lower bound valid for the entire sum.

\leaf{gates}{How to stop at a gate}
Call a subset \(S\) of the \(d\) rows balanced if
\(d/3\le |S|\le 2d/3\). For \(d\ge4\), extract from any circuit
output the terms with degree one in each row. Grouping the variables
by row turns the resulting form into a tensor.

\claim{Gate lemma.}{A circuit with \(s\) operations gives a sum
over at most \(2^d\) oriented balanced cuts. Each summand has
matrix rank at most \(s\) on its own cut.}

At gate \(g\) let \(P_{g,S}\) denote the part with degree one in the
rows of \(S\) and degree zero in every other row. A product with
children \(u,v\) obeys
\[
                  P_{g,S}=\sum_{A\subseteq S}P_{u,A}P_{v,S\setminus A}.
\]
The rule holds without any assumption about the other components.
Additions and subtractions act with their signs. Begin at the output
with all rows. Expand a component while it has more than \(2d/3\)
rows. At a product keep expanding a larger child, resolving ties to
the left, and put the other factor in the surrounding product.
The chosen child has more than \(d/3\) rows. On first reaching a
balanced set, stop. A single input cannot carry that many rows.

\begin{center}
\begin{tikzpicture}[x=1.3cm]
\node[dot,label=above:{\(10\)}](a)at(0,1){};
\node[dot,label=below:{\(2\)}](b)at(-1,0){};
\node[dot,label=above:{\(8\)}](c)at(1,0){};
\node[dot,label=below:{\(3\)}](d)at(.1,-1){};
\node[draw=sea,circle,inner sep=3pt,fill=mist](e)at(2,-1){\(5\)};
\draw (b)--(a) (c)--(d);\draw[wire,->](a)--(c)--(e);
\node[align=left,anchor=west] at (3,0){Rows at the stop \(S\)\\[3pt]
Remaining rows \(S^c\)\\[3pt]Context sizes \(2+3\)};
\end{tikzpicture}
\end{center}

Every visit to a particular stopping pair \((g,S)\) gives the same
\(P_{g,S}\). Sum the signed surrounding products to obtain one
polynomial on \(S^c\). Each pair therefore supplies one rank-one
term. There are at most \(s\) choices for \(g\) on a given cut.
This counts a gate with arbitrary reuse only once. \donepf

\note{See \book{I.36.6, p.~158}. The expansion follows the gate decompositions
of Valiant, Skyum, Berkowitz and Rackoff \cite[pp.~642--643]{vsbr}
and Hrube\v{s} and Yehudayoff \cite[Lemma~2]{hy}.}

\leaf{price}{Putting different cuts on one scale}
We use the following theorem of OpenAI \cite[Thm.~1.1 and Lemma~2.1]{geo},
in the language of Strassen's spectrum \cite[Thm.~3.10]{str}.
A site is a point in a real Hilbert space, even when the tensor
entries have characteristic two. Group legs at a common site.
A local map means a tensor product of linear maps, one per site.

\term{Euclidean price theorem.} There is a compatible assignment
of a real number \(H(T;x)\) to each nonzero tensor \(T\) with leg
positions \(x\). It is unchanged by unused sites, decreases weakly
under local maps, and adds on tensor products grouped by site. Put
\(H(0;x)=-\infty\). On a finite set \(P\) of positive diameter,
\(H=W(P)\log_2\Phi_P\), where \(\Phi_P\) adds on direct sums,
multiplies on tensor products and is one on nonzero simple tensors.
With \(g\) standard Gaussian in the span of \(P-P\), put
\[
 W(P)=\sqrt{2\pi}\,\E\max_{x\in P}\langle g,x-x_0\rangle,
 \qquad x_0\in P .
\]
The expectation is independent of \(x_0\). A common label of \(q\)
values at the sites of \(P\), the tensor
\(\sum_{j=1}^q\bigotimes_{x\in P} e_j\), costs \(W(P)\log_2q\).
All nonzero tensors on a single site cost zero.

\term{Three consequences.} For two sites at distance \(a\),
\(\E\max(0,a g_1)=a/\sqrt{2\pi}\). Thus the cost of \(E_q\) is
\(a\log_2q\). Contracting a leg with one end of this wire and keeping
the other end moves the leg this distance. This is a linear
contraction at the original site, so the cost increases by at most
the wire price.

For \(L\) tensors in the same format, locally identifying the
blocks of their direct sum gives their ordinary sum. Hence
\[
 H\Big(\sum_{\ell=1}^L T_\ell;x\Big)
 \le\max_\ell H(T_\ell;x)+W(P)\log_2 L .                      \tag{4}
\]
Here \(P\) consists only of the final sites. Different internal sites
can be used in the estimates of the separate terms. This last point
is why the compatibility assertion matters.

\note{Book, Theorems I.43.2 and I.44.1, pp.~176--177. The common-label
formula is used again for a triangle on p.~\pageref{sites}.}

\leaf{closed}{Why the price comparison survives limits}
For a fixed tensor format, the price sublevel \(\{H\le b\}\) is
Zariski closed. To see this, take a tensor \(U\) in its closure.
Let \(v\) be the dimension of the full tensor space. For each
positive integer \(l\), the map \(T\mapsto T^{\otimes l}\) is
polynomial. The linear span of the images of the sublevel is closed,
so contains \(U^{\otimes l}\). Its dimension is at most
\(\binom{v+l-1}{l}\), by expanding the map in monomials.
Nonzero scalar multiplication is an invertible local map. By (4),
\[
 lH(U)\le lb+W(P)\log_2\binom{v+l-1}{l}.
\]
The last logarithm is \(O_v(\log l)\). Divide by \(l\) and pass to
the limit. This argument uses no symmetrization by \(l!\)
\book{Lemma I.42.1, p.~172}.

\term{The common set of endpoints.} Give every edge of \(G\) a
unit vector at one end and its negative at the other. Write \(P\)
for the set of endpoints, allowing different indices to occupy
the same position. For \(S\subseteq V\), write \(v_S\) for the sum
of the vectors on incidences at vertices of \(S\). Internal pairs
cancel. Let \(w=\log_2q\).

\begin{center}
\begin{tikzpicture}[x=.95cm,y=.95cm]
\foreach \k in {0,1,2}{
\coordinate (a\k) at (-4,1.15-\k*1.15);
\coordinate (b\k) at (-1,-1.15+\k*1.15);
\draw[wire](a\k)--(b\k);
\foreach \n in {a,b}{\node[dot] at (\n\k){};}}
\draw[->,ink](-.4,0)--(.55,0);
\coordinate (u)at(2.5,0);\coordinate(v)at(4.5,0);
\foreach \k in {0,1,2}{\node[dot](l\k) at (1.1,1.15-\k*1.15){};
\node[dot](r\k)at(5.9,1.15-\k*1.15){};
\draw[wire](l\k)--(u) (r\k)--(v);}
\draw[adv](u)--node[above]{\(R\)}(v);
\foreach \i/\q in {u/x,v/{-x}}{\fill[rust](\i)circle(2.5pt)node[below=4pt]{\(\q\)};}
\node at (-2.5,-1.65){independent wires};\node at (3.5,-1.65){one rank factorization};
\end{tikzpicture}
\end{center}
\figtext{Incidences only. The left has one shared index per edge. The right
describes a single summand that has rank at most \(R\) on its cut.
A crossing of lines does not join any indices.}

The target costs exactly \(2|E|w\). A rank-\(R\) summand can be
made from a single wire between \(x\) and \(-x\). At each end send
the rank basis vector to the corresponding vector of the rank
factorization, then move its split legs to the prescribed endpoints.
We choose the direction of \(x\) after seeing the cut.

\leaf{finite}{A finite lower bound on the gate count}
Let \(e=|E|\). Suppose the coefficient tensor of (3) lies in the
closure of sums of \(L\) terms, each of rank at most \(R\) on a cut
\(S\) satisfying \(\|v_S\|\ge b>0\). Choose \(x=t v_S/\|v_S\|\).
For a unit vector \(p\),
\[
 \|p-x\|\le 1-\langle p,x\rangle+\tfrac12 t^2 .
\]
This follows from the tangent line to the square root at one.
The opposite side has sum \(-v_S\). The two movements together,
including the rank wire, cost at most
\[
             2ew-2t(wb-\log_2 R)+ewt^2 .
\]
Use (4), closure and the target price. Divide by \(2t\) and
minimize over \(t>0\). This proves Zhou's estimate
\cite[Thm.~6.22, (44), p.~119]{zhou}
\[
               \log_2 R\ \ge\ wb-\sqrt{weW(P)\log_2 L}.     \tag{5}
\]
For \(L=1\) take \(t\downarrow0\).

\term{Complete graph.} At \(i\) on edge \(ij\), use
\(p_{ij}=(e_i-e_j)/\sqrt2\). For \(|S|=j\),
\[
 v_S=(d\one_S-j\one)/\sqrt2,\qquad
 \|v_S\|^2=dj(d-j)/2 .
\]
Set \(j_d=\lceil d/3\rceil\) and \(b_d=\sqrt{dj_d(d-j_d)/2}\).
The minimum on the balanced range is \(b_d\ge d^{3/2}/3\).
For a finite set of unit vectors,
\(W(P)\le\sqrt{4\pi\ln|P|}\), since
\(\E\exp(\lambda\max\langle g,p\rangle)\le |P|e^{\lambda^2/2}\).
Thus \(W(P)\le2\sqrt{2\pi\ln d}\).

By the gate lemma and the linear coefficient extraction, (5) with
\(L=2^d\) gives \book{VII.15.1, p.~483}
\[
 \log_2 B_d(f_{d,m})\ge m b_d-\sqrt{m\binom d2 W(P)d}.
\]
If \(m\ge100\sqrt{\ln d}\), the loss divided by \(md^{3/2}\)
is at most \((2\pi)^{1/4}/10<1/6\). Hence
\[
                   \log_2 B_d(f_{d,m})>md^{3/2}/6 .          \tag{6}
\]

\chapterx{3}{Clique and cover}{endpoints}{One weight per vertex, carried by a cycle}
Suppose \(4\le d\le K\) and \(d\,2^{m(d-1)}+K-d\le N\).
Build \(d\) active parts. Part \(i\) has one vertex per possible
report \(\sigma_i\) of its \(d-1\) incident \(m\)-bit labels. Add
\(K-d\) singleton parts. Set to zero edges within parts and edges
touching unused vertices. A surviving \(K\)-set meets every part
exactly once.

Between two active parts put zero on disagreement about their
shared label. On the other pairs we must still insert the variables
\(X^i_{\sigma_i}\) of (3). Use a directed cycle through the active
parts. Put each table entry on the edge leaving its part, on
agreement. Put one on every remaining allowed edge, including
those incident to the singletons.

\begin{center}
\begin{tikzpicture}
\foreach \i/\x/\y in {1/0/1.2,2/4.5/1.2,3/4.5/-1.2,4/0/-1.2}{
\node[rounded corners,draw=ink,fill=pale,inner sep=5pt](p\i)at(\x,\y){\(\sigma_{\i}\)};}
\draw[wire,->](p1)--node[above]{\(X^1_{\sigma_1}\)}(p2);
\draw[wire,->](p2)--node[right]{\(X^2_{\sigma_2}\)}(p3);
\draw[wire,->](p3)--node[below]{\(X^3_{\sigma_3}\)}(p4);
\draw[wire,->](p4)--node[left]{\(X^4_{\sigma_4}\)}(p1);
\draw[dashed,ink](p1)--(p3) (p2)--(p4);
\node[anchor=west,text width=5.3cm,align=left]at(6.5,0){Every pair checks one equality. The four arrows also carry the tail's entry. A dashed edge has value one on agreement.};
\end{tikzpicture}
\end{center}

Every consistent choice of reports has exactly one underlying edge
assignment. Conversely that assignment gives one unordered set.
There is no \(K!\) factor. Thus (6) and (2) give, for
\(m\ge100\sqrt{\ln d}\),
\[
 \log_2 B_{D_K}(L_{N,K})>
 \frac{md^{3/2}}6-\log_2\big(2(D_K-d+1)\big).                 \tag{7}
\]
Indeed all \(\binom N2\) variables occur, so \(B_{D_K}\ge2\).
With \(h=D_K-d\), (2) gives \(B_d(f_{d,m})\le
(h+1)B_{D_K}+2h+1\le 2(h+1)B_{D_K}\).

\note{The compatibility test is from \cite[\S9, p.~26]{vp}.
Placing the weights on a cycle avoids an additional part
\book{VII.16.2, pp.~484--485}. The fixed-grid projection of
\cite[Thm.~5.1]{wang} instead uses at most four incident labels.}

\leaf{moving}{Choosing the alphabet when the size moves}
First take \(4\le K\le N/2\). The choice of \(d\) has two costs.
Each row must fit in the vertex set. Each edge must be wide
enough for the gain in (6) to exceed the charge for all cuts.
For \(u=\log_2 N\) use
\[
 d=\min\left\{K,\left\lfloor\frac{u}{500\sqrt{\ln u}}\right\rfloor\right\},
 \qquad m=\left\lfloor\frac{u}{2(d-1)}\right\rfloor .
\]
For large \(N\) this gives \(m\ge100\sqrt{\ln d}\),
\(m\ge u/(3d)\), and \(d2^{m(d-1)}\le d\sqrt N\le N/2\).
Consequently (7) gives
\[
 \log_2 B_{D_K}(L_{N,K})\ge u\sqrt d/18-O(u).                 \tag{8}
\]
The implied constant is absolute. For \(d\) above a sufficiently
large absolute threshold the first term absorbs the error. Below
the threshold every edge variable occurs, so the active-variable
bound on p.~\pageref{models} gives at least
\(\log_2(\binom N2-1)\). This also covers \(K=2,3\) and proves
(1) throughout the lower half.

\term{Why the scale stops here.} In this construction the number
of bits in a row is \(B=m(d-1)\). The gain before losses has order
\(B\sqrt d\). The ratio of the loss in (5) to that gain is bounded
by a constant times \((\ln d)^{1/4}/\sqrt m\).
Thus the useful choice \(m\asymp\sqrt{\ln d}\) gives order
\(B^{3/2}/(\ln B)^{1/4}\).

There is a converse for this particular comparison. With maximum
incident bit load \(B\), unit antipodal placements, two moving sites
per cut and the common mean-width charge for the choice of cut,
the largest bridge width ruled out by the test has precisely that
order. See \cite[Eq.~(12) and Thms.~1--2]{hub} and
\book{VII.7.1, p.~437} for the optimized tests and their hypotheses.
This is a limitation of that proof. A circuit of matching size
has not been constructed by estimating the charge.

The upper half of the clique range requires a separate map. A
projection to \(K\) parts would leave too few vertices for even
one useful alphabet when \(N-K\) is small.

\leaf{star}{A polynomial identity for complements}
On the old vertex set \([n]\) put
\[
 E=X[[n]],\qquad R_i=\prod_{j\ne i}X_{\{i,j\}},\qquad
 A_i=X[[n]\setminus\{i\}],\qquad A_iR_i=E .
\]
For \(S\ne\varnothing\), \(T=[n]\setminus S\), count each edge in
the following products.
\[
 X[S]\prod_{i\in T}R_i=E\,X[T],\qquad
 X[S]\prod_{i\in S}A_i=E^{|S|-1}X[T].                        \tag{9}
\]
An edge in \(T\) occurs twice in the first product and \(|S|\)
times in the second. Every other edge occurs once and \(|S|-1\)
times respectively. Both identities hold over \(\Z\).

Adjoin a vertex \(*\) with incident weights \(Z_i\).
Subtract the specialization \(Z=0\) from \(Z=A\). The surviving
cliques contain \(*\), so use \(|S|=K-1\) in (9).
\claim{Star identity.}{For \(2\le K\le n+1\) and \(j=n+1-K\),
\[
 L_{n+1,K}(X;A)-L_{n+1,K}(X;0)=E^{K-2}L_{n,j}(X).            \tag{10}
\]}
The subtraction cancels equal terms in every characteristic.
For \(n=4\), \(K=3\), the clique \(\{*,1,2\}\) contributes
\(X_{12}A_1A_2=E X_{34}\).

\term{Removing the factor.} We must use the identity at zeros of the
edge variables as well. Replace all variables by \(1+zU_i\) and
work modulo \(z^{D_j+1}\). The multiplier \(M=E^{K-2}\) has
constant term one. Compute its inverse by
\[
 b_0=1,\qquad b_l=-\sum_{i=1}^{l}M_i b_{l-i},
 \qquad M_i=[z^i]M(1+zU).
\]
Multiply the difference by this inverse and take coefficient \(D_j\).
Homogeneity gives \(L_{n,j}(U)\). This defines a linear map on
the whole source coefficient space. For an arbitrary input form
the difference need not be divisible by \(M\), but multiplication
by the fixed truncated inverse is always defined.

\note{Book, (VII.79)--(VII.80) and Lemma VII.16.3, pp.~485--486.
The recurrence is formal division by a unit with known constant
term. It uses no division gates.}

\leaf{cover}{The four families at both ends}
For \(K>N/2\) use \(n=N-1\), \(j=N-K\) in (10). First compute
the source component as on p.~\pageref{models}. Then simulate every gate
in the truncated ring, at cost at most \((D_j+1)^2\) operations per
gate. All the stars can be formed with \(O(N^3)\) products, and the
multiplier by powering. Thus for an absolute \(C\)
\[
 1+B_{D_j}(L_{n,j})\le N^C(1+B_{D_K}(L_{N,K})).
\]
Here \(j\le n/2\). The logarithmic loss \(O(u)\) is absorbed as in
(8), using the active-variable bound for bounded \(j\), including
zero and one. This proves (1).

Write \(Y[S]=\prod_{i\in S}Y_i\). The other three families are
\[
 \begin{aligned}
 C_{N,K}&=\sum_{|S|=K} Y[S]X[S],\\
 V_{N,K}&=\sum_{|S|=K} Y[S]X[[N]\setminus S],\\
 A_{N,K}(E,Y)&=V_{N,K}(1-E,Y).
 \end{aligned}
\]
In the last line the \(E_{ij}\) are independent adjacency variables.
At a Boolean adjacency matrix only vertex covers survive.
Putting \(Y=1\) in the first two recovers \(L_{N,K}\) and
\(L_{N,N-K}\). The top component of the last is
\((-1)^{D_{N-K}}V_{N,K}(E,Y)\). The cost of the substitutions
in (2) is polynomial in \(N\). The active edge count again absorbs
the logarithmic loss when the distance is bounded. Hence (1)
holds at degree \(D_K+K\) for \(C\) when \(K\ge2\), and at
degree \(D_{N-K}+K\) for both covers when \(N-K\ge2\).

\term{The criterion.} If \(k=\min(K,N-K)\) is bounded, listing at
most \(N^k\) subsets and doing \(O(N^2)\) work per subset suffices.
If \(k\) is unbounded, a subsequence has \(k\to\infty\), and (1)
excludes every polynomial bound there. This is enough to rule out
one polynomial for the whole sequence. For a sequence oscillating
between bounded and increasing distances, growth faster than every
polynomial need not hold on every term. The degeneracies
\(K=0,1,N-1,N\) are covered by enumeration.

\leaf{fpt}{Why a parameter-dependent prefactor fails}
Bl\"aser and Engels \cite[Defs.~4.1--4.15]{be} consider families
with polynomially many variables in \(N\) and degree polynomial in
\(N+K\). In \(\VFPT\) an exact circuit of size at most \(f(K)N^a\)
is required for one constant \(a\). The function \(f\) can be
arbitrary. The class \(\VW\) allows a sum over Boolean vectors
of weight \(K\) of a constant-depth, polynomial-size arithmetic circuit
with at most one unbounded fan-in gate on each path, and closure
under fixed-parameter substitutions.

Such substitutions allow size index \(r(N)s(K)\) with \(r\)
polynomially bounded, a parameter bounded in terms of \(K\), and
input polynomials of fixed-parameter bounded degree and circuit
size. The degree subclasses require a family of components
of degrees \(t(K)\) of one family indexed by \(N\).
The inclusions without strictness follow from
\cite[Lemmas~6.1--6.2, p.~3:10]{be}.

\claim{Separation over every field.}{
\[
 \VFPT\subsetneq\VW,\qquad
 \VFPT_{\rm deg}\subsetneq\mathrm{VW}_{\rm deg}[1].
\]
Weighted clique witnesses both. The symbolic general vertex-cover
polynomial witnesses the first.}

For \(b\in\{0,1\}^N\) put \(r_i=b_i\) for clique and \(r_i=1-b_i\)
for cover. Sum over the vectors of integer weight \(K\) the product
\[
 \prod_{i<j}\big(1+(X_{ij}-1)r_ir_j\big)
              \prod_i\big(1+(Y_i-1)b_i\big).
\]
One unbounded product suffices. Substituting \(Y=1\) or \(X=1-E\)
gives the other variants. Also \(C_{N,K}\) is the degree
\(K(K+1)/2\) component of \(\sum_{j=0}^N C_{N,j}\).

If an exponent \(a\) worked, choose a fixed \(K\ge4\) so large
that \(c\sqrt K>a\) in (1). Let \(N\) grow with that \(K\)
fixed. The factor \(f(K)\) is constant and the degree-component
bound already exceeds the proposed exact size. \donepf

\note{This answers the symbolic cover question of \cite[Example~4.3 and
Remark~5.2]{be}. See \book{VII.16.7, p.~495}.}

\note{For a fixed Boolean adjacency matrix, Engels
\cite[Problem~4.8 and Thm.~4.4.1, pp.~68--69]{engels} gives
\(\VFPT\) membership. To count each cover once, take an edge \(uv\).
Either select \(u\), or exclude \(u\) and select all its neighbors.
Remove the decided vertices, multiply by the selected weights and
decrease the budget accordingly. On an edgeless graph use the
elementary symmetric polynomial of the remaining degree. There
are at most \(2^K\) leaves if over-budget branches are discarded.}

\chapterx{4}{Exact exponents}{fixed}{A label on a vertex, a variable on an edge}
Now fix \(k\ge3\) and a field. For \(2\le r<k\), define
\[
 P_{k,r}(n)=\sum_{a\in[n]^k}\ \prod_{I\in\binom{[k]}r} Z_{I,a|_I},
 \qquad \alpha_{k,r}=\limsup_{n\to\infty}
                       \frac{\ln s_F(P_{k,r}(n))}{\ln n}.     \tag{11}
\]
List the labels in each restriction in increasing order of the
positions in \(I\). Here each vertex chooses a label. For \(r=2\)
the variables live in pair tables. This reverses the roles of the
indices in (3). See Zhou \cite[Def.~2.36, pp.~42--43 and (48), p.~136]{zhou}.

\note{Equation (11) is the homomorphism form of Austrin, Kaski and
Kubjas \cite[(3.14), p.~17]{akk} for the complete \(r\)-uniform
hypergraph. For \(r=2\) their tensor network model requires
\(\Omega(n^{\lceil 2k/3\rceil})\) operations
\cite[Thm.~1.2(1), p.~7]{akk}. Here \(s_F\) allows arbitrary arithmetic
circuits, so the network lower bound does not imply a bound on (11).}

\claim{Exact comparison.}{For \(L,C,V,A\) at both \(K=k\)
and \(K=N-k\), the limsup exponent of exact size in \(N\) is
\(\alpha_{k,2}\). All eight lower limits also agree with the lower
limit in (11). \book{VII.16.5, pp.~489--491}.}

\term{The small end.} Partition the vertices into \(k\) parts of
size \(\lfloor N/k\rfloor\), discarding surplus vertices by zero
edges. Zero within-part edges force one vertex per part. On other
edges use the pair tables. Conversely, in \(P_{k,2}(N)\) put
\(Z_{ij,u,v}=X_{uv}\) for \(u<v\) and zero otherwise, for \(i<j\).
Only the increasing ordering of each set survives. Thus
\[
 s_F(P_{k,2}(\lfloor N/k\rfloor))
 \le s_F(L_{N,k})\le s_F(P_{k,2}(N)).                           \tag{12}
\]
A unary weight can be attached to any incident pair table in
\(O_k(N^2)\) operations for all its entries.

\term{The remaining difficulty.} The upper bound for
\(L_{N,N-k}\) needs a circuit that multiplies all edges left after
\(k\) omissions, with \(k\) separate omission labels. Once the labels
belong to disjoint classes, an edge knows at most two of those
labels. We next partition all omission sets into just
\(O_k((1+\log N)^{k-1})\) cases. The disjointness must be obtained
without counting the same set several times.

\leaf{records}{A unique record for the omitted set}
Use equal-length binary labels for \(1,\ldots,N\), in order, of
length \(b=\lceil\log_2(N+1)\rceil\). For the sorted omissions
\(a_1<\cdots<a_k\), record the first differing bit \(h_i\) of
\(a_i,a_{i+1}\) from the left. Put \(D=\{h_1,\ldots,h_{k-1}\}\).
Also record \(a_i|_D\) for every \(i\). There are at most
\(b^{k-1}2^{k(k-1)}\) records.

For \(i<j\) the first bit distinguishing \(a_i\) and \(a_j\) is
\(\min_{i\le l<j} h_l\). Indeed, a prefix class is an interval,
and at that bit the sequence inside their common prefix goes from
zero to one. In particular all the restrictions \(a_i|_D\) are
distinct.

\begin{center}
\begin{tikzpicture}[x=.68cm,y=.61cm]
\foreach \x in {1,2,4}{\fill[mist] (\x-.44,.46)rectangle(\x+.44,-3.45);}
\foreach \i/\b/\w in {0/{0,0,1,0,1}/000,1/{0,1,0,1,0}/011,2/{1,0,0,0,0}/100,3/{1,0,0,1,1}/101}{
\foreach \j [count=\x] in \b {\node at (\x,-\i) {\(\j\)};}}
\foreach \i/\l in {0/000,1/011,2/100,3/101}{
\node at (7.4,-\i){\texttt{\l}};\draw[->,sea](5.7,-\i)--(6.42,-\i);}
\node at (3,.97){five bits};\node at (7.4,.97){selected};
\node[align=left,anchor=west] at (9.25,-1.45){\(h=(2,1,4)\)\\[4pt]\(D=\{1,2,4\}\)};
\end{tikzpicture}
\end{center}
\figtext{The bits chosen from consecutive comparisons distinguish all four omissions.
The first row restricts to \(000\), even though its full label is nonzero.}

For each proposed record with distinct restricted words, let \(G_i\)
consist of vertices with the prescribed word for position \(i\).
Put unused words in \(G_0\). Forbid labels outside \(G_i\) in
position \(i\). Use zero entries in adjacent pair tables to enforce
the given order and first differences. These tests are also
sufficient, since they reconstruct the record from the tuple.
Thus inconsistent records give zero and every admissible tuple has
one record.

Omit one vertex in each \(G_i\), \(i>0\). Edges inside \(G_0\) are
a common scalar. Edges within \(G_i\) and from there to \(G_0\)
depend only on \(a_i\). Between \(G_i,G_j\) the required entry is
the product outside row \(a_i\) and column \(a_j\). This last table
seems to have a cost of order \(N^4\) if formed entry by entry.

\leaf{corners}{Four corners and one truncated inverse}
\begin{center}
\begin{tikzpicture}[x=.55cm,y=.48cm]
\fill[mist](0,0)rectangle(9,6);
\fill[rust!17](0,2)rectangle(9,3);
\fill[rust!17](3,0)rectangle(4,6);
\draw[step=1,ink!55,thin](0,0)grid(9,6);
\foreach \a/\b/\c/\d in {0/0/2.6/1.6,0/6/2.6/3.4,9/0/4.4/1.6,9/6/4.4/3.4}
\draw[wire,->](\a,\b)--(\c,\d);
\node[left] at (0,2.5){\(a_i\)};\node[above]at(3.5,6){\(a_j\)};
\node[text width=6.4cm,anchor=west]at(10.3,3){The four rectangles are disjoint.
Their products use each retained edge once. An empty rectangle contributes one.};
\end{tikzpicture}
\end{center}

Compute all products anchored at one corner by taking prefix
products along rows and then down columns. Reverse either or both
orders to obtain the other corners. Four lookups and three
multiplications per entry now suffice. For an internal class put
the edge variables strictly above the diagonal, ones elsewhere, and
remove the row and column of the same omitted vertex. A single
row deletion and vertex products with one deletion use prefix and
suffix products. No inverse of an edge value is used.

Each record therefore costs \(s_F(P_{k,2}(N))+O_k(N^2)\).
Weights on the chosen or omitted set are unary products or products
with one deletion per class. For covers, the edge-carrying set is
the complement and the vertex factors live on the other side.
The affine substitution \(X=1-E\) costs \(O(N^2)\) either way.
All these quadratic costs are absorbed by the active variables
of \(P_{k,2}(N)\).

For the reverse inequality at \(N=n+1\), use (10) with \(j=k\).
Now the given circuit is exact. Each operation in the truncated
ring through degree \(D_k\) has constant cost depending on \(k\).
Form \(E,R_i\) in \(O_k(n^2)\) operations altogether, and
\(A_i=E/R_i\) by the unit recurrence after the shift. Powering the
common factor takes \(O_k(\log n)\). Hence
\[
 s_F(L_{n,k})\le O_k\big(n^2+s_F(L_{n+1,n+1-k})\big).
\]
The active edges absorb \(n^2\). Put vertex factors equal to one
for the other lower bounds. Together with (12) the two comparisons
preserve both limits, since \(\lfloor(N-1)/k\rfloor\) visits every
large integer and the record count is \(N^{o(1)}\). \donepf

\note{For \(k=3\), (11) is a trace of three matrices after reindexing.
Zhou \cite[Thm.~7.12, pp.~138--139]{zhou} gives exponent \(9/4\)
over every field, using the matrix multiplication theorem \cite{matrix}.}

\chapterx{5}{The factor one half}{triangle}{Three factors from a single gate}
Encoding all incident labels at each of \(d\) vertices in (6) costs
\(m(d-1)\) bits per vertex. With \(d\) fixed and \(m\to\infty\),
(5) gives \(b_d/(d-1)\sim\sqrt d/3\) as \(d\) grows.
We now prove a larger coefficient for (11). Write
\[
 \beta_d=\begin{cases}
           \sqrt{d+2}/2& d\text{ even},\\[2pt]
           (d+1)/(2\sqrt d)& d\text{ odd}.
          \end{cases}
\]
\claim{Pair-table bound.}{For every field and fixed \(2\le r<d\),
\[
 \liminf_{n\to\infty}
 \frac{\ln(1+B_{\binom dr}(P_{d,r}(n)))}{\ln n}
       \ge\max\{r,\beta_d\}.                                  \tag{13}
\]
For \(r=2,\ d\to\infty,\ d\sqrt{\ln d}=o(\ln n)\), the lower ratio
is at least \((1/2-o(1))\sqrt d\), uniformly in the field.}

There are two changes. We need an expensive tensor with nearly
\(\ln n\) effective information per row, whose entries factor over
pairs of rows. A Vandermonde determinant will supply it. First we
find the decomposition against which to measure that tensor.

Use the recursion on p.~\pageref{gates}, now with \(h=\lceil d/2\rceil\).
Expand while the current component has at least \(h\) rows.
At a multiplication continue through one child with at least \(h\)
rows if possible, preferring the left. Otherwise keep both children
\(A,B\). Both are nonempty, and \(h\le|A|+|B|\le2h-2<d\).
The remaining rows \(C\) belong to the context. Thus \(A,B,C\)
are nonempty and each has size at most \(\lfloor d/2\rfloor\).

The tensor is the sum over ordered partitions of the contributions
\[
       \sum_{g=1}^s U_{g,A}\otimes V_{g,B}\otimes W_{g,C}.
\]
Only the context \(W_{g,C}\) is summed over visits. The two
children are fixed by the gate and their row sets. We therefore
have one label \(g\) at three sites. There are at most \(3^d\)
partitions \book{VII.18.3, p.~515}.

\leaf{sites}{Why the charge is a semiperimeter}
Use natural logarithms for the remainder of this proof, with
\(\HH=(\ln2)H\). The price of a common \(s\)-valued label at
three sites \(y_A,y_B,y_C\) is
\[
 \tfrac12\big(\|y_A-y_B\|+\|y_B-y_C\|+\|y_C-y_A\|\big)\ln s.
\]
Indeed the range of three real numbers is half the sum of their
pairwise absolute differences. By Gaussian symmetry the expected
maximum, after translating one point to zero, is half the expected
range. Use \(\E|\langle g,v\rangle|=\sqrt{2/\pi}\|v\|\)
in the definition of \(W\). This also covers collinear points.

Put the output rows at the regular simplex
\(x_i=\sqrt{d/(d-1)}(e_i-\one/d)\). Write
\(u_I=\sum_{i\in I}x_i\) for the part sums. A small motion
towards \(y_I\) shortens the total distance to part \(I\) at
initial rate \(\langle u_I,y_I\rangle\). We want the largest total
rate at semiperimeter one.

Form a triangle with vertices \(z_{AB},z_{BC},z_{CA}\) such that
\[
 z_{AB}-z_{CA}=u_A,\quad z_{BC}-z_{AB}=u_B,\quad
 z_{CA}-z_{BC}=u_C.
\]
It closes since the sums add to zero. It is acute because
\(\langle u_I,u_J\rangle=-|I||J|/(d-1)\) for distinct parts.
Translate its circumcenter to zero and write \(R\) for the radius.
Then
\[
 \sum_I\langle u_I,y_I\rangle
 =\sum_{IJ=AB,BC,CA}\langle z_{IJ},y_I-y_J\rangle
 \le 2R .
\]
The bound is attained. Take the positive barycentric coordinates
\(\lambda_{IJ}\) of zero and prescribe
\[
                 y_I-y_J=2\lambda_{IJ} z_{IJ}/R .
\]
These differences sum to zero and their lengths sum to two.
Set \(y_A=0\). All three sites have norm at most two.

\term{Why optimize separately?} The \(x_i\) do not change between
partitions. Only the three positions for the particular gate label
depend on the partition. All terms can still be added using (4).

\leaf{extreme}{The least favorable sizes}
\begin{center}
\begin{tikzpicture}[scale=1.13]
\coordinate (o) at (0,0);\coordinate(a)at(90:1.55);
\coordinate(b)at(210:1.55);\coordinate(c)at(330:1.55);
\draw[ink!40](o)circle(1.55);
\draw[->,ink](c)--node[right]{\(u_A\)}(a);
\draw[->,ink](a)--node[left]{\(u_B\)}(b);
\draw[->,ink](b)--node[below]{\(u_C\)}(c);
\foreach \p in {a,b,c}{\draw[wire,->](o)--(\p);\node[dot] at (\p){};}
\node[above]at(a){\(z_{AB}\)};\node[left]at(b){\(z_{BC}\)};\node[right]at(c){\(z_{CA}\)};
\coordinate(A)at(6,1.3);\coordinate(B)at(6,-1.3);\coordinate(C)at(8.252,0);
\draw[wire,->](B)--(A);\draw[wire,->](C)--(B);\draw[wire,->](A)--(C);
\node[above]at(A){\(y_A\)};\node[below]at(B){\(y_B\)};\node[right]at(C){\(y_C\)};
\node[ink]at(3.76,.4){\(\parallel\)};
\end{tikzpicture}
\end{center}
\figtext{Equal parts, with each triangle drawn at its own scale. The radius
to \(z_{AB}\) and the difference \(y_A-y_B\) point upwards.
The other radii determine the other two directed differences.}

Let \(a,b,c\) be the sizes of \(A,B,C\). The first triangle has
squared side lengths \(a(d-a)/(d-1)\) and its cyclic variants.
The Gram determinant for \(u_A,u_B\) is
\[
 \frac{ab((d-a)(d-b)-ab)}{(d-1)^2}=\frac{dabc}{(d-1)^2}.
\]
Its area is \(\sqrt{dabc}/(2(d-1))\). Dividing the product of the
three lengths by twice the area gives
\[
              2R=\sqrt{\frac{(d-a)(d-b)(d-c)}{d(d-1)}} .     \tag{14}
\]
For \(a\ge b>1\) and \(a<\lfloor d/2\rfloor\), replacing
\((a,b)\) by \((a+1,b-1)\) decreases the numerator product.
Repeating after reordering gives
\[
 \begin{array}{c|c|c}
 d&\text{extreme sizes}&(2R)^2\\ \hline
 2h&(h,h-1,1)&(d+2)/4\\
 2h+1&(h,h,1)&(d+1)^2/(4d).
 \end{array}
\]
Thus every partition saves at least \(\beta_d\) in the linear
term for one unit of common-label price
\book{VII.18.4, pp.~515--516}.

We still need the same linear coefficient in the actual transport
cost. A tensor with too few usable letters could lose the entire
gain. We track the number of letters at each weight before
truncating the alphabet.

\leaf{weights}{Counting letters by their weight}
Give each letter \(a\) at row \(i\) a weight \(t_i(a)\le0\).
For a tensor \(T\), let \([T^{\otimes l}]_\gamma\) restrict each row
to words whose total weight is \(\gamma_i\). Put
\[
 \BB_x(T)=\sup_{l\ge1}\frac1l\max_\gamma
       \left(\HH_x([T^{\otimes l}]_\gamma)+\sum_i\gamma_i\right).
\]
There are only polynomially many weight vectors in \(l\) for
fixed finite alphabets, by counting letters. The maxima are
superadditive in \(l\), since a projection can prescribe separate
weights on two successive blocks. The supremum is their limiting
rate. Sublevels are closed by applying p.~\pageref{closed} to every
polynomial sector map.

\term{Sums.} Expand the \(l\)-th power of a sum of \(L\) tensors
into \(L^l\) words. For each word permute the copies together by
summand, a local change. Split each row's prescribed weight among
the \(L\) groups. This adds only polynomially many terms in \(l\)
for fixed \(L\). The definition bounds the price plus the total
weight of each product by \(l\max_j\BB_x(T_j)\). Apply (4) and
divide by \(l\) to obtain
\[
 \BB_x\Big(\sum_j T_j\Big)\le\max_j\BB_x(T_j)+W(\{x_i\})\ln L.
                                                                    \tag{15}
\]

\term{Transport.} If \(T\) costs at most \(P\) at sites \(y_i\)
in ordinary natural-log price and \(r_i=\|x_i-y_i\|>0\), then
\[
       \BB_x(T)\le P+\sum_i r_i\ln\sum_a e^{t_i(a)/r_i}.       \tag{16}
\]
The word count in sector \(\gamma_i\) is at most \(e^{-\gamma_i/r_i}(\sum_a e^{t_i(a)/r_i})^l\).
Restrict first at \(y_i\) and move just those indices. The
term \(-\gamma_i\) cancels the prescribed weight. At distance
zero use the maximum weight. This proves (16).

\note{OpenAI \cite[Lemma~11.1, pp.~49--51]{circ} and
\book{I.59.1, p.~228}. The supremum is taken with each format
fixed before \(n\) grows.}

\leaf{exterior}{The exterior estimate used in the proof}
For an even \(q\), give each of the \(d\) rows \(q\) slots. Put
\(D=dq\), \(M\ge100\ln D\), \(\theta_j=M(2j-1-q)/q\), and take
a \(D/2\) by \(D\) matrix with columns
\(c_{ij}=(1,\xi_{ij},\ldots,\xi_{ij}^{D/2-1})^{\mathsf T}\).
The tensor \(U_0\) on row subsets \(a_i\subseteq[q]\) is the
determinant of the selected columns in row and slot order if
\(\sum |a_i|=D/2\), and zero otherwise. Use weights
\[
 t(a)=\sum_{j\in a}\theta_j-\sum_j\max(\theta_j,0),\qquad
 F(r)=\sum_j r\ln(1+e^{-|\theta_j|/r}).
\]
Then \(r\ln\sum_a e^{t(a)/r}=F(r)\).

\term{Exterior input.} We state precisely the specialist estimate
needed here. For \(l\) colors, take columns \(c_{ij}\otimes e_h\),
\(1\le h\le l\), ordered by row, slot, color. In each slot specify
a number \(k_{ij}\) of colors to select. The tensor \(\Omega_l(k)\)
has as entries the determinants of these selections, with total
\(lD/2\). For the simplex sites, there are distinct parameters
\(\xi_{ij}\in\K\) for which
\[
 \sup_{l,k}\frac{\HH_x(\Omega_l(k))+\sum_{ij}\theta_j k_{ij}}{l}
 \ge d\sum_j\ln(1+e^{\theta_j})-C M(1+D/q^2).               \tag{17}
\]
This is the unit-radius case of \book{I.55.2, pp.~217--220},
with the sector definition in (I.190), p.~209. It is the one
exterior estimate used below. The proof there refines the
threshold-rank argument of \cite[\S\S8--10]{circ} by bounding fourth
moments of changes of rank on insertion.

\term{Returning to one determinant.} Reorder selected columns by
color. After a fixed permutation of rows the determinant is the
product of the \(l\) individual determinants, or zero when a color
has the wrong count. Reordering within a row costs just a local
sign. The remaining sign is
\[
 (-1)^{\sum_{i<i'}\sum_{h>h'}p_{ih}p_{i'h'}},
\]
where \(p_{ih}\) is the parity of the number chosen at row \(i\)
in color \(h\). Only these parity words have to be shared.

\leaf{alphabet}{Keeping almost the full logarithm of the alphabet}
At the origin form the tensor of those signs and send one \(l\)-bit
word to each unit row, at cost \(dl\ln2\). Locally retain the
word with the prescribed parity. The slot counts fix each row
weight, so the resulting projection of the corresponding sector of
\(U_0^{\otimes l}\) gives \(\Omega_l(k)\). Subtracting the bias shift
in \(t\) from (17) gives
\[
 \BB_x(U_0)\ge dF(1)-d\ln2-C M(1+D/q^2).                    \tag{18}
\]
In characteristic two all the signs are one and this step is free.

Write \(v=\ln n\), \(d=o(v)\), and let
\[
 f_z(r)=r\ln(1+e^{-z/r}),\quad J=\int_0^\infty f'_z(1)\,dz,
 \;\; M=500\ln v,\;\; \eps=((d+\ln v)/v)^{1/4}.
\]
Choose \(q\) the largest even integer at most
\((1-3\eps)Mv/J\). The positive biases are midpoints of mesh
\(2M/q\) on \([0,M]\). Each absolute value occurs twice.
Since \(f'_z(1)=\ln(1+e^{-z})+z/(1+e^z)\) decreases to zero
and has integrable tail \(O((1+z)e^{-z})\), the upper and lower
rectangle sums give
\[
 H_*=F'(1)=(1-3\eps)v+O(1),\qquad
            \sup_{1/2\le r\le2}|F''(r)|=O(v).
\]
Indeed \(f_z''(r)=z^2 e^{z/r}/(r^3(1+e^{z/r})^2)\le C e^{-z/4}\)
there. Also \(M\ge100\ln D\) eventually and
\(M(1+D/q^2)=O(\ln v)\).

Retain the alphabet \(V=\{a:-t(a)\le H_*-F(1)+\eps v\}\).
By summing \(e^{t(a)}\), we have \(|V|\le e^{H_*+\eps v}\).
For \(0<\delta\le1/2\), split the exponential of each excluded
weight into the fractions \(1/(1+\delta)\) and \(\delta/(1+\delta)\).
Taylor's formula gives
\[
 \ln\sum_{a\notin V}e^{t(a)}
 \le\frac{F(1+\delta)-\delta(H_*-F(1)+\eps v)}{1+\delta}
 \le F(1)+\frac{C\delta^2v-\delta\eps v}{1+\delta}.
\]
A sufficiently small fixed multiple \(\delta\) of \(\eps\) saves
\(c\eps^2 v\) in this logarithm.

\leaf{vandermonde}{Fitting the determinant into the pair tables}
Split \(U_0\) into its restriction \(U\) to \(V^d\) and \(d\) pieces
indexed by the first excluded row. By (16) from the origin each
discarded piece costs at most \(dF(1)-c\eps^2v\). The sum charge
is \(O((\ln d)^{3/2})\) by (15). Since
\(d+\ln v=o(\eps^2v)\), (18) implies
\[
                     \BB_x(U)\ge dF(1)-O(d+\ln v).            \tag{19}
\]
The retained tensor can be projected and included back by zero
padding, both weight-preserving local maps.

A label in row \(i\) will now be \((a_i,s_i)\), with \(a_i\in V\)
and \(0\le s_i\le D/2\). This fits in \([n]\) since
\(H_*+\eps v+\ln(D/2+1)\le v\). Use tests on consecutive pairs
and at the ends to impose
\[
 s_0=0,\qquad s_i=s_{i-1}+|a_i|,\qquad s_d=D/2 .
\]
They give exactly one extension precisely for tuples of the correct
total size. For these tuples the determinant equals
\[
 \prod_i\prod_{\substack{j<l\\j,l\in a_i}}(\xi_{il}-\xi_{ij})
 \ \cdot\
 \prod_{i<i'}\prod_{\substack{j\in a_i\\l\in a_{i'}}}
                                      (\xi_{i'l}-\xi_{ij}).    \tag{20}
\]
The second product splits into pair tables. Put each within-row
product and the variable \(X_{i,a_i}\) on the outgoing cycle edge
as on p.~\pageref{endpoints}. Forbidden entries are zero.

\begin{center}
\begin{tikzpicture}
\foreach \i/\x/\t in {1/0/{\{1,2\},2},2/3.3/{\{2\},3},3/6.6/{\{1\},4},4/9.9/{\varnothing,4}}{
\node[draw=ink,rounded corners,minimum width=22mm,minimum height=8mm,fill=pale](r\i)at(\x,0){\(\t\)};}
\foreach\i/\j in{1/2,2/3,3/4}\draw[wire,->](r\i)--(r\j);
\draw[wire,->](r4.north)to[bend right=12](r1.north);
\draw[adv,dashed](r1.south)to[bend right=12](r3.south);
\draw[adv,dashed](r2.south)to[bend right=12](r4.south);
\end{tikzpicture}
\end{center}
\figtext{Four rows with two slots each, before truncation. All six
pairs carry factors in (20). Only the three straight edges have
to check the running count after the initial test.}

The output is \(g_U=\sum U_{a_1\ldots a_d}\prod_i X_{i,a_i}\).
The cost of implementing each substitution is at most one
multiplication by a scalar. This realizes the tensor from (19)
inside \(P_{d,2}(n)\) \book{VII.18.2, pp.~513--515}.

\leaf{compare}{The comparison and its error terms}
Put \(s=B_{\binom d2}(P_{d,2}(n))\). First convert to full
approximation, then perform (20) and extract the row component.
Every table entry is active, so the substitutions cost at most
\(s+1\) extra gates. By p.~\pageref{degree} the new budget \(S\)
satisfies \(\ln S\le\ln(1+s)+O(\ln d)\).

For each actual circuit, put the three factors for a partition at
\(\tau y_I\), \(0<\tau\le1/4\). The common gate label costs at
most \(\tau\ln S\). Sending the letters to the \(x_i\) costs, by
(16), at most the sum of \(F(\|x_i-\tau y_I\|)\) for \(i\in I\).
Since \(\|y_I\|\le2\), Taylor's formula and (14) bound the sum by
\[
                 dF(1)-\tau H_*\beta_d+Cvd\tau^2 .
\]
Adding at most \(3^d\) partitions costs \(O(d\sqrt{\ln d})\).
Use closedness and (19), cancel \(dF(1)\) and divide by \(\tau\).
This gives
\[
 \ln S\ge H_*\beta_d-Cvd\tau-C(d\sqrt{\ln d}+\ln v)/\tau .
\]
Choose \(\tau=\sqrt{(d\sqrt{\ln d}+\ln v)/(vd)}\).
Both errors divided by \(v\sqrt d\) tend to zero when
\(d\sqrt{\ln d}=o(v)\), including fixed \(d\). Also
\(H_*/v\to1\). This proves the claimed coefficient for pairs.

For fixed \(d,r\), assign each pair to a containing \(r\)-set.
Replace every \(r\)-entry by the product of the entries assigned
to it, restricted to the indicated labels. Empty products are one.
The result is \(P_{d,2}\), and the \(O_{d,r}(n^r)\) cost is
absorbed by the active variables. Those variables also give the
lower exponent \(r\) in (13). \donepf

\term{Back to \(N\) vertices.} For growing \(k\) in the stated
range, use parts of size \(n=\lfloor(N-1)/k\rfloor\).
Then \(\ln n\sim\ln N\), and the losses of order \(\ln N\) from
(10) and the cover substitutions are \(o(\sqrt k\ln N)\).
At fixed \(k\) the exact comparison on pp.~\pageref{fixed}--\pageref{corners}
gives the endpoint result. Whether \(\alpha_{d,r}=o(d)\)
for fixed \(r\), as asked in \cite[Problem~8.4, p.~149]{zhou},
remains open in this argument.

\chapterx{6}{Powers and multiples}{powers}{What remains visible under Frobenius}
For a positive integer \(e\), let \(Q=p^{v_p(e)}\) in
characteristic \(p>0\) and \(Q=1\) in characteristic zero.
If \(f\) occurs with multiplicity \(e\) in \(G\), the useful
factor extracted from \(G\) is \(f^Q\). A derivative of \(f^Q\)
may vanish identically even though every coefficient of \(f\)
is still encoded in the output.

Write \(\HC_N\) for the sum of the directed edge products over
single cycles on \([N]\), counted once as permutations, and
\(\Per_N\) for the sum over all permutations. OpenAI
\cite[Thm.~1.1, p.~1]{circ} gives degree-component lower bounds
\(\exp(\Omega((\ln N)^2/(\ln\ln N)^2))\) for the former and,
outside characteristic two, the latter, at a threshold depending
on the characteristic.

\claim{Power theorem \book{VII.17.1, p.~506}.}{
There are absolute \(a,c>0\). Fix the characteristic \(\chi\).
For \(N\ge N_\chi\) let \(f\) be \(\HC_N\), or \(\Per_N\) when
\(\chi\ne2\). One may also take any of \(L,C,V,A\) when
\(\min(K,N-K)\ge\lceil(\log_2N)^{A_\chi}\rceil\).
If \(G\ne0\) contains \(f\) with multiplicity \(e\) and
\(u=\ln(2Q)\le a\sqrt{\ln\ln N}\), then
\[
             \ln(1+\B(G))\ge(\ln N)^{1+c/u}.                \tag{21}
\]
Extra variables and arbitrary degree are permitted. For homogeneous
\(G\) of polynomially bounded degree one can use \(B_{\deg G}\)
with a threshold also depending on that bound.}

In particular every fixed positive power of \(\HC_N\) has
superpolynomial cost over each fixed field. The larger class of
multiples entails a separate factor argument. After that step the
difficulty is to force all occurrences of a row in a product tree
to select the same letter. A single cut can split every row between
the two children. We keep the repeated coefficients themselves.

The proof below develops this part of the argument. We specify the
geometric and simulation inputs for the two cases separately, so
the characteristic-dependent threshold in (21) is visible.

\leaf{root}{Recovering the right power of a factor}
Work over \(\K\). For an irreducible factor \(f\) of degree \(m>0\)
in \(G\), the full recovery estimate is
\[
 \B(f^Q)\le C(mQ)^2\lceil\log_2(2Q)\rceil(1+\B(G)).
                                                               \tag{22}
\]
See \book{I.72.7, pp.~290--292}, following the displaced root
method of Dutta, Saxena and Sinhababu \cite[pp.~8--9]{dss}.
Here is the algebra that determines the power.

Write \(G(x+yb)=D(x,y)^{Qv}U(x,y)\) with \(D=f(x+yb)\),
\(v=e/Q\). Choose \(b\) so \(\deg_y D=m\) and \(D_y\ne0\).
An irreducible polynomial over the algebraic closure has a
nonzero partial, since otherwise it is a \(p\)-th power. The
translation is an automorphism after adjoining \(y\). Thus \(D\)
is separable over \(\K(x)\) and coprime to \(U\).
At a generic \(x=a\) it has \(m\) distinct nonzero roots,
none shared with \(U\). Lift them degree by degree to
\(\rho_i(X)\) at \(x=a+X\), using the nonzero derivative.

Put \(z=y^Q\) and \(D^Q=\Psi(x,z)\). The roots of \(\Psi\)
are \(\sigma_i=\rho_i^Q\). Write
\[
 G(x+yb)=\sum_{j<Q}y^j P_j(x,z),\qquad
 U=\sum_{j<Q}y^j U_j(x,z),\qquad P_j=\Psi^v U_j.
\]
At each root some \(U_j\) is a unit. One generic linear combination
\(B\) of the \(P_j\) therefore has local form
\(B=(z-\sigma)^v V\) with \(V\) a unit at every branch. With
\(\Delta=z-\sigma\), the displaced step satisfies
\[
 z'=z-vB/B_z+t,\qquad z'-\sigma
      =t+\frac{\Delta^2 V_z}{vV+\Delta V_z}.
\]
The right denominator is a unit since \(v\ne0\) in the field.
Starting at \(z=\sigma(0)+t\) keeps the actual divisions legal
over \(\K(t)\). At \(t=0\) the initial error has order at least
\(Q\) in \(X\) and the order doubles. Through degree \(mQ\)
the product of the lifted factors, with its leading scalar,
recovers \(\Psi\), hence \(f^Q\) by setting \(y=0\) and undoing
the translation.

\leaf{transfer}{The order of the coefficient limits}
For (21) one only needs polynomial overhead in \(mQ\). The
following direct implementation explains why the degree of \(G\)
does not enter. Replace \(x\) by \(a+z_0 X\), truncate in \(z_0\)
through \(mQ\), and compute in the free algebra with basis
\(1,y,\ldots,y^{Q-1}\) and relation \(y^Q=z\) at each iterate.
Carry the derivative with respect to \(z\) along by the product rule
before evaluating \(z\) at that iterate. Multiplication and
inversion of truncated units have polynomial cost in \(mQ\).
Inversion only requires the inverse of the scalar constant term.

There is a potential loss from copying the entire circuit at each
iteration. One evaluates \(G\) afresh with the previous iterate
as a shared input. The polynomial cost of that evaluation is
added at each step. There are \(m\) branches and \(O(\log(2m))\)
steps. Take the approximation of \(G\) to its limit first, with
generic displacement fixed. The denominators there are nonzero.
Equivalently, on the open set where these finitely many constant
terms are nonzero the computation defines a regular map on the
coefficient space. Its image of a closure lies in the closure of
its image. Then let \(t\) specialize to zero, using the regular
error formula on p.~\pageref{root}. This proves the polynomial
loss needed here. The finer estimate (22) uses fast evaluation.

\term{Why these factors qualify.} In a multiaffine product each
active variable belongs to just one factor. The monomial supports
then multiply as a Cartesian product. In \(L_{N,K}\), \(K\ge3\),
two incident edges in distinct factors would allow mixing a clique
containing both with one missing the common vertex. Its degree at
that vertex would be strictly between zero and \(K-1\).
Thus all edges belong to one factor. The case \(K=2\) is linear.
In \(C,V\) the vertex weights are forced by the edge set, and
mixing factors would violate this rule. The affine cover change
is invertible. For permutations and directed cycles, edges sharing
a tail or a head are mutually exclusive and hence lie in the same
factor. The incidence graph is connected for \(N\ge3\), omitting
loops for cycles. See \book{I.72 and VII.16.4, pp.~486--487}.

Now (10) can be raised to \(Q\): the difference of the two powers
is the power of the difference. The same unit recurrence works.
All reductions cost \(O(\ln N)\) in logarithmic size in the range
of (21).

\leaf{pieces}{A tree records positions before it records gates}
For a \(d\)-row form \(g_T=\sum_{\boldsymbol j}T_{\boldsymbol j}
\prod_i X_{i,j_i}\), a positive integer \(Q\), and any field,
\[
 [\prod_i X_{i,j_i}^Q]\,g_T^Q=T_{\boldsymbol j}^Q.
\]
All \(Q\) choices must be the same tuple. In particular a zero-one
tensor survives exactly. More generally, prescribe the coefficients
of \(\prod_i X_{i,j_i}^{q_i}\), \(1\le q_i\le Q\),
\(D=\sum_i q_i\). All other coefficients are free.

For a circuit of size \(s\) on \(d q_0\) variables, use
\(G_0\le C(1+s+d q_0)\) slots for gates and inputs. Its positive
degree components have the form
\[
 \begin{split}
 P_{g,1}&=\sum_{i,j}A_{gij}X_{ij},\\
 P_{g,t}&=\sum_{h=1}^{t-1}\sum_{a,b}
             B_{g,t,h,a,b} P_{a,h}P_{b,t-h}\quad(t\ge2).
 \end{split}
\]
At degree \(t\), substitute away additions and multiplications by
degree-zero components in gate order. This leaves only products
of lower positive degrees, or the linear inputs for degree one
\cite[Lemma~16.1, pp.~65--66]{circ}.

Expand into ordered full binary trees with \(D\) leaves. Mark each
leaf by its row, with the specified multiplicities. At target entry
\(\boldsymbol j\), use \(A_{g,i,j_i}\) at every leaf of row \(i\).
The internal entries are the \(B\)'s, summed over the gate slots on
tree edges. Child order is already specified. No factorial occurs.
There are at most \(L=(4d)^D\) marked trees.

For \(2\le r\le d\), cut bottom up whenever a remaining subtree
has at least \(r\) nodes. Each resulting piece has at most \(2r-1\)
nodes and all except possibly the last have at least \(r\).
There are at most \(2dQ/r\) cut edges. Choose one leaf row as the
representative of each piece with leaves, joining all its leaf rows
to it by edges in a graph on \([d]\). Ignore loops and repetitions.
Each row lies in at most \(Q\) such pieces, so the maximum degree
is at most \(2rQ\). Pieces with no leaves may use row one and add
no edges. This constructs a graph per marked tree, before assigning
any gate slots.

\leaf{place}{One placement for all marked trees}
Let \(\mathcal X_\chi\) be the class of complete geodesic
\(\mathrm{CAT}(0)\) spaces admitting compatible spectral prices
in characteristic \(\chi\) \cite[\S2.2]{circ}. A uniform expanding
family means regular multigraphs of bounded fixed degree and
unbounded order for which, for every map to every such space,
the mean squared distance between independent uniform vertices
is at most a common constant times its mean across a random edge.

Suppose first there is no such family. Two geometric inputs are
used. Here \(d\) is large and even, \(w=d^2\), \(m=\log_2d\).
In a metric cone use
\(\langle x,z\rangle=(\|x\|^2+\|z\|^2-\rho(x,z)^2)/2\),
where \(\rho\) denotes distance from point to point and norms are
distances from the tip.

\term{Placement \book{VII.17.2, pp.~506--508}.}
There are common unit row sites \(x_i\) with barycenter the tip,
and, for each of the \(L\) graphs, sites \(z_i\) in one priced cone
satisfying
\[
 \begin{aligned}
 \sum_i\langle x_i,z_i\rangle&\ge c_0d\sqrt m,
       &\max_i\|z_i\|&\le C\sqrt{m+\log_2 L},\\
 \rho(z_i,z_j)&\le\sqrt m \quad\text{for all pairs},\\
 \rho(z_i,z_j)&\le\sqrt{\log_2(2+2rQ)}
                                  \quad\text{on graph edges}.
 \end{aligned}
\]
The last bound comes from coding a neighboring letter by its
index in the neighbor list. The argument in the book first obtains
an average score for each distribution on graphs, then combines
placements by minimax and quadratic products. We use homogeneous
prices on the cone, with a spare Euclidean factor. The product
subclass \book{I.50.7, p.~201} permits adjoining a line. Each
wire costs its length times its log alphabet size. For more than
two sites we use the ball estimate on p.~\pageref{sharing}.

\term{Binary tensor \book{I.59.2, pp.~228--232}.}
A single zero-one tensor \(T_{d,w}\) of side \(q_0\) with
\(w\le\ln q_0\le Cw\) has entries computable in time polynomial
in \(w\). At these sites local linear maps take it to a weighted
tensor of price at least
\[
                 d\mathcal F(1)-O(d+m^5).
\]
Its letter contributions in (16) are bounded by \(\mathcal F(r)\)
with \(cw\le\mathcal F'(1)\le Cw\) and
\(|\mathcal F''(r)|\le Cw\) on \([1/2,2]\). Packing symbolic
minors before interpolation lets the tensor precede the choice of
sites. Only its local maps need to depend on them.

\leaf{sharing}{How much repeated letters cost}
Put \(y_i=\tau z_i\) with \(\tau=\eta/(dQ\sqrt m)\) for a small
absolute \(\eta>0\). Evaluate each piece at its representative's
site. The cut edges carry gate slots and cost at most
\(2\tau dQ\sqrt m\,\ln G_0/r\). Supply one common \(q_0\)-valued
label to \(y_i\) and all pieces using row \(i\). A local map
\(e_j\mapsto e_j^{\otimes l}\), extended linearly, repeats a
basis label within one site.

There are at most \(Q+1\) sites per row, all within
\(\tau\sqrt{\log_2(2+2rQ)}\) of \(y_i\). A diagonal on \(l\)
sites in a radius-\(R\) ball costs at most
\(C R\sqrt{\ln(2l)}\ln q_0\) \cite[Lemma~2.2]{circ}.
Thus the row charge is \(O(\tau d w\sqrt{u\ln(2+2rQ)})\).
It applies to the original letters. Apply the local linear maps
only after leaving a free copy of each letter at \(y_i\).

Since \(\ln L=O(dQm)\), we have
\(\tau\|z_i\|=O(\eta/\sqrt{dQ})\).
Expanding \(\rho(x_i,\tau z_i)\) by the cone law and using the
score on p.~\pageref{place}, transport costs at most
\[
 d\mathcal F(1)-c_1\tau d w\sqrt m+C\tau^2w d^2Qm .
\]
The quadratic error takes at most half the saving for small
\(\eta\). Adding the trees costs \(O(\sqrt m\,\ln L)\) by the ball
bound. Apply closure, cancel the common leading cost and obtain
\[
 \frac{c w}{Q}\le C\left(
  \frac{\tau dQ\sqrt m}{r}\ln G_0+
  \tau dw\sqrt{u\ln(2+2rQ)}+dQm^{3/2}+d+m^5\right).          \tag{23}
\]
Choose \(r=\lfloor\exp(b\ln d/u)\rfloor\) with \(b>0\) sufficiently
small. For \(u\le a_0\sqrt{\ln d}\) the expression
\(u\ln(2+2rQ)\le(b+3a_0^2)\ln d\) makes the second term
absorbable. The last three terms are \(o(w/Q)\).
Thus \(\ln G_0\ge c'wr/Q\). Decrease \(a_0\) so
\(r/Q\ge\exp(b\ln d/(2u))\) eventually. Since \(\ln q_0=O(w)\),
\[
             \ln(1+s)\ge w\exp(b'\ln d/u).
\]
This is the repeated-coefficient bound \book{VII.17.3, pp.~509--511}.

\leaf{twocases}{Completing the argument for powers}
Take \(d\) the largest even integer below \(\kappa\sqrt{\ln N}\)
for a sufficiently small constant \(\kappa>0\). In the case without expansion
\(w=d^2\asymp\ln N\).
The projection in \book{I.60, pp.~232--235 and VII.17, p.~512}
computes the address of an entry of \(T_{d,w}\), checks the
entry, and supplies one selected variable per row. It uses order
at most \(\exp(Cw)\) in Hamiltonian cycle, or permanent outside
characteristic two. For clique, the trace construction in
\book{I.71.2, p.~283} uses \(w^{O(1)}\) parts and at most
\(d q_0+w^{O(1)}\) vertices before singleton padding.
These bounds fit by the choices of \(\kappa,A_\chi\).
Now \(\ln d\ge(\ln\ln N)/3\) eventually. Applying (23) to the
repeated coefficients gives (21) after the \(O(\ln N)\) loss.

\term{The other case.} If the class does admit a uniform expanding
family, one uses the signed polynomials of \book{I.61, pp.~235 ff.,
and (VII.80a), pp.~487--489}. The expansion estimate there gives
\(\log_2(1+B_{NQ}(f^Q))\ge c_\chi N^{\delta_\chi}\)
for cycles and the indicated permanent, for characteristic powers
\(Q\le N^{\delta_\chi}\) in positive characteristic. For clique
the intermediate signed degree-\(t\) form has logarithmic cost
at least \(t^\sigma\) after powering for \(Q\le t^{b/2}\)
with \(b,\sigma>0\). Its compatibility representation has polynomial
size in \(t\), including the sites. Set \(t=\lceil(\ln N)^B\rceil\)
with \(B\sigma>2\). Then \(Q\le t^{b/2}\) eventually, and
increasing \(A_\chi\) fits the sites. In characteristic zero
\(Q=1\) and (22) with the unpowered bounds suffices.

\term{Scope.} For \(Q=1\), (1) and (22) imply that polynomial
cost of a nonzero multiple forces bounded \(k\). The converse
for existence follows by taking the factor itself. An arbitrary
cofactor can of course be expensive.

For fixed \(Q>1\), in the absence of uniform expansion one can
use (20) with \(Q\)-th roots of the scalar entries. Each specified
repeated coefficient recovers the original determinant. Thus
polynomial cost again forces bounded \(k\)
\book{VII.18.5, pp.~517--518}. At bounded \(k\) one may take
the \(Q\)-th power of the factor. The case of arbitrarily slowly
growing \(k\) without the expansion hypothesis remains open for
\(Q>1\). The bound (21) holds unconditionally in its stated range.

\chapterx{7}{Graph patterns}{widths}{When a single matrix supplies every edge}
Let \(F_0=(U,V,E)\) be a bipartite multigraph. For the shared
matrix of variables \(X=(X_{ij})_{1\le i,j\le n}\) put
\[
 H_{F_0,n}=\sum_{\alpha:U\to[n],\,\beta:V\to[n]}
            \prod_{uv\in E} X_{\alpha(u),\beta(v)} .
\]
An algebraic branching program is a directed acyclic graph summing
the products of affine edge labels along source-to-sink paths.
A formula is a circuit without reuse. A tree decomposition assigns
bags of vertices to the nodes of a tree, covering all vertices and
edges, with the bags of each vertex connected. Width is maximum
bag size minus one. Treewidth minimizes this quantity. Pathwidth
uses a path. Treedepth is the minimum height in vertices of a
rooted forest making every edge join comparable vertices.

\term{Width theorem.} In characteristic zero, for polynomial-size
patterns indexed by \(n\), the three criteria for polynomial size are
\[
\begin{array}{c|c|c}
\text{model}&\text{bounded parameter}&\text{witness to unboundedness}\\ \hline
\text{circuit}&\text{treewidth}&\text{square grid}\\
\text{branching program}&\text{pathwidth}&\text{complete binary tree}\\
\text{formula}&\text{treedepth}&\text{path}.
\end{array}
\]
They also apply to the degree-component border versions. The
upper bounds store the images of one bag, multiply local edge
factors and sum over images forgotten at the parent. Along a path,
entries multiply a single incoming value. On a forest, sum over
each vertex image with its ancestors fixed and multiply the child
formulas. Height \(h\) requires at most \(n^h\) copies per vertex.

Wang \cite[Thms.~4.5--4.6 and 5.2]{wang} gives width criteria
including single loopless patterns beyond the bipartite case.
For independent edge tables the results apply in every
characteristic. The shared matrix changes this. If
\(u=p^{\lfloor\log_p n\rfloor}\) in characteristic \(p\),
\[
 H_{K_{u,u},n}=\sum_{a\in[n]^u}
        \left(\sum_j\prod_i X_{a_i,j}\right)^u
        =\sum_{b,j}X_{bj}^{u^2}
\]
by two applications of Frobenius. The width is unbounded, yet a
polynomial-size formula suffices.

\leaf{minor}{A minor projection that adds with one sign}
Fix a connected simple graph \(S\) with an edge. Orient its edges
for indexing and write
\[
 Q_{S,m}(Y)=\sum_{a:V(S)\to[m]}\prod_{e=uv} Y^e_{a(u),a(v)},
 \qquad b_S=\sum_{v\in V(S)}2^{\deg_S(v)-1}.
\]
Suppose \(b_Sm\le n\). Use \(b_Sm\) states of \([n]\) of the
form \((v,i,\sigma)\), where \(i\in[m]\) and the signs on the
edges incident to \(v\) multiply to one. For each oriented
\(e=uv\), define symmetric entries by
\(M_{\beta,\alpha}=M_{\alpha,\beta}\) and
\[
 M_{(u,i,\sigma),(v,j,\tau)}=t_e\,\sigma_e\tau_e\,Y^e_{ij}.
\]
All unspecified entries vanish. Let \(J\) be the all-ones matrix.
The same linear map for every pattern is
\[
             P\longmapsto[\prod_e t_e]\,P(J+I+M).
\]
On \(H_{F_0,n}\) its value is \(\lambda_{F_0}Q_{S,m}\), where
\(\lambda_{F_0}\) is a nonnegative integer, positive exactly
when \(S\) is a minor of the underlying graph.

Indeed, choosing \(J\) deletes an edge, choosing \(I\) contracts it,
and a surviving term uses every marker exactly once. At a contracted
vertex with color \(v\), a nonempty proper subset of the incident
signs gives sum zero. Flip one used and one unused sign. For the
full set the sum is \(2^{\deg_S(v)-1}\). Thus all incidences of a
color occur at one contracted vertex. Unmarked components give
factors \(n\). The free labels \(i\) sum to \(Q_{S,m}\).
Conversely contract a spanning tree in each branch set of a minor
model, keep its specified connecting edges and delete the rest.
This gives a positive contribution. \donepf

On degree \(D\), put \(t_e=z\) for edges in a chosen subset and
zero elsewhere. Inclusion--exclusion imposes use of every edge.
Interpolating degree \(|E(S)|\) in \(z\) then forces one use of
each. At most \(2^{|E(S)|}(D+1)\) evaluations suffice.
See \book{VII.16.9, p.~497} and the deletion and contraction method
in \cite[Def.~8.1 and Lemmas~8.14--8.16]{dps}.

\leaf{signed}{Separating a pattern in a signed sum}
Consider a sum of polynomially many \(a_F H_{F,n}\), with
polynomial-size patterns, no isolated vertices, and side-preserving
isomorphs combined. The width criteria apply with the maximum
over the nonzero terms if the coefficients are positive rationals
or if every side has at most \(n^{1-\eps}\) vertices for one fixed
\(\eps>0\). For the border criterion bound every homogeneous
component by one polynomial \book{VII.16.8, pp.~496--499}.
In the positive case the previous map works degree by degree.
Wang's interpolation \cite[pp.~11--12]{wang} likewise has this
linearity at fixed degree.

For signed coefficients choose one supported pattern and its degree.
Let \(s\) be the largest side size there. The \(H_{F,s}\) in that
degree are linearly independent. In a relation, embed a pattern of
maximum order injectively on both sides. Since there are no isolated
vertices its monomial records all vertices. Another contribution
of at most that order must also be injective and isomorphic,
and the embedding multiplicity is nonzero in characteristic zero.

Choose evaluation matrices \(T\) giving an invertible value matrix,
possible over an infinite field by independence. For
\(u=\lfloor n/s\rfloor\), substitute \(W\otimes T\) padded by zeros.
Then \(H_{F,n}\) becomes \(H_{F,u}(W)H_{F,s}(T)\).
Linearly combine the evaluations to isolate the chosen pattern
\cite[Lemmas~8.18 and 8.20]{dps}. Apply the minor projection with
\(m=\lfloor u/b_S\rfloor\).

To return to (3), encode the incident labels at each witness vertex
in one of \(m\) states, using \(q=\lfloor m^{1/4}\rfloor\) since
the degrees are at most four. Each edge checks its shared label
and carries the product of the tables assigned to it, at most
two if each vertex chooses an incident edge.

The grid and forest minor theorems \cite[Thm.~1.1]{grid}
\cite[Thm.~1.1]{forest}, and depth-first search for paths, give
arbitrarily large fixed witnesses along subsequences. For side
\(l\), height \(h\), or path length \(l\), the respective bounds
are \(q^{\Omega(\sqrt l)},q^{\Omega(\sqrt h)},q^{\Omega(\log l)}\)
\book{II.3.3, II.4.2, II.5.1}. As \(q\ge c_S n^{\eps/4}\),
choosing the witness first defeats any one polynomial exponent.

\leaf{paths}{Two orders of the same matrix product}
There is a point about the preceding inference for formulas.
Homogenizing at every gate can duplicate subformulas. Instead, to
take degree \(D\) before a substitution \(\pi\), apply the scalar
sampling argument of p.~\pageref{degree} to \(R(T\pi(X))\) and
retain just the desired final component. Each sample copies the
original formula once. An affine leaf after substitution expands
into \(O(n^2+1)\) terms of degree at most two. In a branching
program subdivide parallel paths to achieve the same substitution.
Thus the exponent of the polynomial overhead is independent of
the fixed witness. For the corresponding small-orbit symmetric
models see \cite[Thms.~B, C and E]{dps} and
\book{VII.16.8, pp.~496--499}.

\term{Pairings.} In Ikenmeyer's hypercomputant
\cite[(3.2), (4.16) and (5.3)]{iken}, fix a permutation
\(\sigma\in\mathfrak S_d\). The summand is
\[
 H^\sigma_{n,d}=\sum_{a,b}\prod_{i=1}^d
 X^{i,\sigma(i)}_{a_{i-1},a_i,b_{\sigma(i)-1},b_{\sigma(i)}},
\]
where the internal \(a,b\) indices range independently in \([n]\)
and \(a_0=a_d=b_0=b_d=n\). This is (3) on two paths in orders
\(1,\ldots,d\) and \(\sigma^{-1}(1),\ldots,\sigma^{-1}(d)\).
Coincident edges remain separate. Zeroing all other blocks isolates
this summand in the full sum.

For a uniform permutation the probability of a balanced cut with
fewer than \(3d/16\) crossing edges is at most
\[
 4(d+1)\,2^{-d(h(1/3)-2h(3/32))},
\]
where \(h\) is binary entropy in bits. A cut gives a word of weight
\(j\) in each order. The first bits and at most \(3d/16\) changes
among \(2d-2\) places give at most \(4\cdot2^{2dh(3/32)}\)
pairs of words. A specified second word has probability
\(\binom dj^{-1}\le(d+1)2^{-dh(1/3)}\).
The entropy difference is positive. Put different edges on
orthogonal axes in (5). For every such good fixed pairing this
gives \(\liminf_{n\to\infty}\log_n B_d(H^\sigma_{n,d})
\ge\sqrt{3d/16}\), since the loss is \(O_d(\sqrt{\ln n})\).

\note{See \cite[Lemma~12]{pathsref} and \book{VII.16.10--11,
pp.~500--505} for uniform sizes and the Mallows law proportional
to \(\lambda^{\operatorname{inv}(\sigma)}\). For \(0<\lambda_d\le1\),
one polynomial circuit bound works with high probability for all
\(n\ge d\) exactly when \(\lambda_d\le d^{-a}\) eventually for some
\(a>0\).}

\chapterx{8}{Two rank tests}{cross}{Charging two ranks of the same summand}
For \(X\in\operatorname{End}(F^m\otimes F^l)\), define
\((\Gamma X)_{ij,ab}=X_{ib,aj}\). Put \(r(X)=\rk X\),
\(s(X)=\rk\Gamma X\). For \(0\le\theta\le1\), minimize
\[
             D_\theta(m,l)=\min_{I=\sum X_j}
                         \sum_j r(X_j)^\theta s(X_j)^{1-\theta}
\]
over nonzero summands. In the border version, prescribe positive
integer rank caps \(r_j,s_j\) and require the identity to lie in the
closure of the sums satisfying them over \(\K\). Charge the caps.
Bulgaru \cite[\S12.6, p.~52]{bul} asks for the unrestricted
exponent for the geometric mean.

For \(x=\log_2m,\ y=\log_2 l\) define
\[
 a_\pm(c)=\sqrt{x^2+y^2\pm2xyc},\qquad
 b_\theta=\max_{|c|\le1}\{\theta a_+(c)+(1-\theta)a_-(c)\}.
\]
Over every field both costs are at least \(2^{b_\theta}\) and
at most \(C(2+x+y)^{1+\sqrt{\theta^2+(1-\theta)^2}}2^{b_\theta}\)
\book{VIII.1.1, p.~520}.

\term{Lower bound.} Fix \(c\). If a border list has
\(\eta=\sum_j(r_j/2^{a_+})^\theta
(s_j/2^{a_-})^{1-\theta}<1\), take its \(n\)-fold product.
Assign each word to the smaller normalized rank cap. The sum of
these minima is at most \(\eta^n\). Grouping gives two summands
with respective caps \(2^{na_+}\eta^n\) and \(2^{na_-}\eta^n\),
on their own cuts, before closure. A zero value of \(a_\pm\)
forces the corresponding group to be empty since its cap is below one.

The identity is two wires of widths \(nx,ny\). Put their ends at
opposite unit vectors with directions of inner product \(c\).
The two cut sums weighted by the bit widths have norms \(na_\pm\).
The proof of (5) now charges the quadratic term
\(n(x+y)t^2\) and both cuts save at least
\(2tn\log_2(1/\eta)\). A sufficiently small fixed \(t>0\)
beats the constant charge for adding two terms as \(n\to\infty\).
This contradiction proves the assertion. If a group is empty,
use only the other. The case \(m=l=1\) is immediate.

\term{Upper bound.} Set \(W=2+x+y\), add
\(h=\frac12\log_2 W+C\) to each of \(x,y\) to get \(X,Y\), and
put \(R=\sqrt{2(X^2+Y^2)},\ u=(X-Y)^2/R^2\).
The integral decomposition in \book{I.44.5, pp.~178--180} gives
\[
 r_j\ll\sqrt W\,2^{R\sqrt{t_j}},\qquad
 s_j\ll\sqrt W\,2^{R\sqrt{1-t_j}},
\]
with \(t_j\in[u,1-u]\), at most a constant number per interval
of length \(1/W\). Its factorizations work over every field.

\leaf{six}{Why every bipartition can give the right answer}
Put \(f(t)=\theta\sqrt t+(1-\theta)\sqrt{1-t}\). The maximum
of \(Rf\) on this arc is \(b_\theta(X,Y)\), by setting
\(t=a_+(c)^2/R^2\) at lengths \(X,Y\). Since \(f''\le-1/4\),
at a maximizer \(t_*\) the loss is at least \(R(t-t_*)^2/8\).
As \(R\asymp W\), the Gaussian sum is \(O(\sqrt W)\).
Including the prefactor gives cost \(O(W\,2^{b_\theta(X,Y)})\).

The two norms at each angle are subadditive in the lengths, so
the shift adds at most \(b_\theta(h,h)=2h\sqrt{\theta^2+(1-\theta)^2}\).
This gives the upper bound \book{VIII.1.1, pp.~520--521}.
At equal lengths the maximum is on a quarter circle. The exponent in
\(N=m=l\) is \(2\sqrt{\theta^2+(1-\theta)^2}\), hence \(\sqrt2\)
at equal weight.

\term{The six-site question.} Write \(T_q(J)\) for the coefficient
tensor of (3). On two shores of \(r\) vertices each put
\[
                 G=T_q(K_{r,r}),\qquad H=T_q(K_r\sqcup K_r).
\]
A restriction uses one linear map per vertex from the local space
of \(G\) to that of \(H\). A border restriction takes the Zariski
closure over \(\K\) of this image.

\begin{center}
\begin{tikzpicture}[x=1.05cm,y=.94cm]
\foreach\i in {1,2,3}{\foreach\j in {1,2,3}{\draw[wire,opacity=.7](0,\i)--(2.5,\j);}}
\foreach\i in {1,2,3}{\node[dot]at(0,\i){};\node[dot]at(2.5,\i){};}
\foreach\x in {6.1,9.3}{
\draw[wire](\x,3)--(\x-1,1)--(\x+1,1)--cycle;
\node[dot]at(\x,3){};\node[dot]at(\x-1,1){};\node[dot]at(\x+1,1){};}
\node at (3.85,2){\(\longrightarrow\)};
\node at (1.25,.42){source};\node at (7.7,.42){target};
\end{tikzpicture}
\end{center}
For a cut placing \(a\) left and \(b\) right vertices on the
same side, the excess crossing count in \(G\) equals
\[
           r(a+b)-2ab-a(r-a)-b(r-b)=(a-b)^2 .
\]
So every grouped rank comparison permits the conversion. Every
Euclidean comparison does too. Project onto a Gaussian line and
integrate the cut inequalities over thresholds to compare the
sums of absolute differences. Taking expectation recovers
Euclidean length times the same constant on both sides.

\leaf{finitepower}{The cost of requiring the same local maps}
In fact \(H\) is outside the restriction closure for every
\(r\ge3,\ q\ge2\) \book{IX.1.1, p.~579}. A tensor power simply
changes \(q\) to \(q^N\) by concatenating edge labels. Thus the
failure persists at every equal power.

Take \(r=q=3\), and call the image closure \(X\). Suppose
\(H\in X\). Group the six sites by any perfect matching across
the shores. Each matched source edge disappears. Both grouped
graphs are triangles with doubled edges. Thus \(X\) lies in the
grouped orbit closure and \(H\) in its open orbit, constraining
the tangent space for every matching.

To see the dimension bound, split each target edge space as the
line of \(E_q\) plus a complement of dimension \(q^2-1\).
A vertex variation can use any subset of its incident edges.
Intersecting the grouped tangent spaces leaves the ungrouped
stars and nine additional components, one edge from each triangle.
Indeed a subset must be covered by one matched pair for every
matching. If both shores occur, the sets of possible common
endpoints must have total size greater than three. This forces
one edge on each shore. The orbit tangent calculation, including
separability in positive characteristic, is
\book{IX.2.1 and (IX.4), pp.~580--581}, following
\cite[Cor.~3.7]{bdg}. Counting the empty subset once and each
singleton once gives
\[
 \dim X\le 6q^4-6q^2+1+9(q^2-1)^2=1009\quad(q=3).
\]
Now use labels in \(\Z/3\), independently of the coefficient field.
Keep triples of sum zero on the left and signed sum zero on the
right, with minus on the diagonal. Each vertex has \(q^2\) outputs.
After fixing any input triple at a site the other five equations
can be solved \book{IX.3.1, p.~581}. Change its report in at least
two positions. Disagreeing edges identify the site and the reports
recover both triples. Thus \(6q^2(q^3-1-3(q-1))=1080\) derivatives
have disjoint nonempty supports. This rank persists on an open set
meeting the preimage of the smooth locus, contradicting the bound.

For \(r=3\), the least exact and border numbers \(a_N,b_N\)
of source copies for \(N\) targets satisfy
\[
                 N<b_N\le a_N,\qquad b_N/N,\ a_N/N\longrightarrow1 .
\]
This follows by applying Ercan's six-point inequality
\cite[Thm.~9.1]{ercan} at each spectral point and then asymptotic
comparison \book{IX.4.1, pp.~583--585}.

\chapterx{9}{Other measurements}{scope}{Three sides and a flat polygon}
A rectangular product has three index sets of sizes \(A,B,C\).
Its tensor is
\[
 T_{A,B,C}=\sum_{i,j,k}e_{ij}\otimes e_{jk}\otimes e_{ki}.
\]
A spectral point \(\chi\) adds on direct sums, multiplies on grouped
products, is normalized on diagonal tensors and is monotone under
restriction. A single wire has multiplicative, nondecreasing value
in its alphabet size. Comparison of integer powers with powers of
two makes this value a power function. Thus
\(\chi(T_{A,B,C})=A^{p_1}B^{p_2}C^{p_3}\).

\claim{All three prices.}{Over every field and over \(\Z\) the
possible triples are precisely \(p\in[0,1]^3\) with \(\sum p_i\ge2\) and
\[
 4(p_1x_2x_3+p_2x_1x_3+p_3x_1x_2)\le(x_1+x_2+x_3)^2
 \quad(x_i\ge0).
\]
See \book{V.17.5, p.~400}, Amanov, van den Berg and Zuiddam
\cite[Prop.~4.14, pp.~28--29]{abvz} and Zhou
\cite[Thm.~4.19, pp.~72--76]{zhou} for the outer bound and field case.}

Taking \(x_i=1\) gives \(\sum p_i\le9/4\). Equality holds at
\(p_i=3/4\) by the sum of squared differences. This explains the
same \(9/4\) in the triangle example. For a direct sum of rectangles
one must maximize the sum at one triple. Maximizing separately
can give incompatible choices.

\term{When do measured lengths force a plane?}
Place the vertices of a convex polygon and an interior point \(0\)
nonexpansively in a complete \(\mathrm{CAT}(0)\) space. Assume
no point is strictly nearer to every placed vertex than the image
of \(0\) \cite[Def.~2.1, Thm.~6.1]{means}. Keep every radius exact.
Additional exact vertex pairs force the filled hull to be isometric
precisely when each diagonal through \(0\) has a measured segment
crossing it strictly. The quantitative sufficiency, with a linear
bound for squared losses, is \book{I.14.16, p.~52}. Necessity has a
short proof. Fold the plane along a missed diagonal. No measured
length changes. The two opposite radii still certify minimality by
the triangle inequality, but distances across the fold decrease.

\leaf{clocks}{The operations that a lower bound counts}
\term{Linear circuits.} Consider \(J\) Fourier transforms of finite
abelian groups of common order \(N\ge2\), forward or inverse,
in separate blocks. On each cyclic factor of order \(a\), take
an \(a\)-th root of unity whose first \(a\) powers have pairwise
unit differences in a nonzero commutative ring \(R\) with identity.
The exact linear circuit cost of the block sum \(T\) satisfies
\[
 cJN\sqrt{\log N}\ \le\ C_R(T)\ \le\
 C_\alpha JN(1+\log N)^\alpha,\qquad \alpha>1/2.
\]
See \book{III.9.4, p.~350} and \cite{fourier}. Why does a lower
bound over fields say anything about this ring? Reduce every gate
modulo a maximal ideal. Roots retain their exact orders, and the
inverse matrix identities survive. Even a system of feedback
equations \(z=Cz+Dx\) with \(I-C\) invertible retains its unique
solution after reduction. An upper bound needs an algorithm that
works in the ring itself.

\term{Bit operations.} For multiplication the analogous scale
concerns elapsed time on a fixed finite-alphabet multitape machine.
Suppose that along an unbounded sequence of \(n\), on two independent
uniform \(n\)-bit inputs, the machine returns their full product by
time \(o(n\sqrt{\log n})\) with probability bounded below by a
positive constant. Then for some fixed \(0<\delta<1\) there is a
deterministic decision algorithm for every \(3\)-CNF formula \(\Phi\)
on \(v\) variables taking
\[
                       2^{O(v^{1-\delta})}\,\mathrm{poly}(|\Phi|)
\]
bit operations \book{IV.7.6--7, pp.~366--367}. This is the exact-output
special case of the result allowing sparse signed errors. The algorithm
need not recognize the fast lengths. See also \cite[Thm.~1.2]{integer}.

\term{Why the qualification matters.} The subexponential counting
bounds of \cite[Thm.~1.1]{sat} and \cite[Thm.~1]{asat} have exponent
\(O(v\log\log v/\sqrt{\log v})\). The displayed scale inside that
\(O\) is \(o(v)\) yet exceeds \(v^{1-\delta}\) by an unbounded
factor for every fixed \(\delta>0\). The conditional multiplier
lower bound uses the hypothesis excluding this latter power saving.

\leaf{local}{Two missing directions in a tangent Hessian}
Let \(f=\det(A_0+L(x))\ne0\) be homogeneous of degree \(m\ge2\),
with \(L\) linear and matrix order \(n>m\). At every zero \(y\),
\[
 \rk H_f(y)\le2n-2,\qquad
 \rk H_f(y)|_{\ker df_y\times\ker df_y}\le2n-4
 \quad\text{if }df_y\ne0.                                      \tag{24}
\]
Here \(H\) is the bilinear Hessian. See \book{X.1.1, p.~591}
and the determinant calculation of Mignon and Ressayre \cite{mr}.

\term{Proof.} At corank at least two the quadratic term is zero or
a two-row determinant up to scale, giving rank at most \(4\).
At corank one make the matrix \(\diag(0,I_{n-1})\) by constant row
and column changes. For the blocks \(a,b,c,D\) of \(L(v)\) in
reading order, the linear and quadratic terms up to common scale are
\(a\) and \(a\,\mathrm{tr}(D)-bc\). This settles the critical case.
At a smooth zero the tangent space is \(a=0\). Its image \(W\) under
\((b,c)\) carries the pairing \(-bc'-b'c\).

Suppose the tangent rank were at least \(2n-3\). Whether \(W\)
has dimension \(2n-3\) or fills the space, the pairing on it is
nondegenerate. Euler's identity gives \(y\) in the tangent radical.
Hence \(a(y)=b(y)=c(y)=0\), so \(A_0=\diag(0,D_0)\), with
\(D_0\ne0\) by degree. Intrinsically \(A_0\) kills the right kernel
and the left kernel kills \(A_0\).

For every tangent \(v\), lift \(y+tv\) to a formal arc on \(f=0\)
by solving successively for a coordinate with unit derivative.
The rank minor persists over the Laurent field since this same
coordinate gives a tangent basis regular at zero. Thus both kernel
identities hold along the arc. The kernels with first entry one
have tails \(-tc(v)+O(t^2)\) and \(-tb(v)+O(t^2)\).
Consequently \(D_0c(v)=b(v)D_0=0\), forcing
\(\dim W\le2(n-1-\rk D_0)\le2n-4\). This contradiction proves
the tangent bound. Restoring one row and column costs at most two.\donepf

\note{With full-rank witnesses this gives \(\dc(\Per_m)\ge
\lceil m^2/2\rceil+1\) for \(m\ge3\) outside characteristic two
\book{X.1.3, p.~591}. Here \(\dc\) is the least pencil order.
For \(m=4\) over \(\C\) the stronger value is \(15\)
\cite[Thm.~1.1]{shesh}.}

\chapterx{10}{Symbolic coefficients}{hasse}{A clique as a Frobenius scalar}
What does a circuit for the equation of a smooth variety tell us
about a circuit for its Hasse invariant? We will realize the whole
polynomial \(P_{k,2}(n)\) of (11) in one cohomology line. Two
presentations give different answers.

\claim{Two families.}{Let \(p\) be prime and \(k\ge3\).
For every \(n\), a division-free circuit of size polynomial in
\(p,k,n\) defines a family of smooth anticanonical hypersurfaces
whose top coherent Frobenius scalar is \(P_{k,2}(n)\). A single
hypersurface with coefficients affine in the pair tables exists
if and only if \(t=\binom k2\le p-1\). In this range one can use
\(O(tn^2+d)\) monomials in \(d=O(p(1+\log_p n))\) coordinates.
For \(n\le p\), we can take \(d=3p+1\).}

\term{The coefficient.} Write \(M=p-1\). For any form of degree
\(d\) in \(d\) variables define
\[
        h_p(F)=[(x_1\cdots x_d)^M]F^M.                         \tag{25}
\]
For a nonzero form in characteristic \(p\) and \(d\ge3\), the sequence
\(0\to\mathcal O(-d)\xrightarrow{F}\mathcal O\to
\mathcal O_X\to0\) on projective space identifies
\(H^{d-2}(X,\mathcal O_X)\) with the top cohomology of
\(\mathcal O(-d)\). Its \v Cech generator is \(e=1/\prod x_i\).
Frobenius lifts on the left as \(s\mapsto F^{p-1}s^p\), since
multiplication by \(F\) then gives \((Fs)^p\). Only terms with
every exponent negative survive in the top quotient. Their degree
is \(-d\), so each exponent is \(-1\). Thus \(ce\mapsto c^p h_p(F)e\).
See Katz \cite[(2.3.7.14), (2.3.7.17), pp.~35--36]{katz}
and \cite[Lemma~3.2]{count}.

\term{The obstruction.} If the displayed coefficients are affine
in parameters, (25) has degree at most \(M\) in them. At fixed \(p\)
a list of \(s\) terms even permits expansion in \(O_p(s^M)\) arithmetic
operations after supplying those coefficients. Counting modulo \(p\)
in \cite[Thm.~3.3]{count} uses a circuit for \(F\). Its expanded
coefficients can already contain products of many parameters. In (11) the edge tables distinguish
all assignments for \(k\ge3\), so the degree is exactly \(t\)
even modulo \(p\). This proves necessity.

\note{The comparison questions in this section were suggested by
Gemini 4 Carbon (Google, High). All identities below are formal.
Evaluation on the finite set of rational points is a different problem.}

\leaf{stabilize}{Imposing smoothness without losing a coefficient}
Let \(G\) have degree \(u\ge1\) in \(u\) coordinates. Choose the
least multiple \(Q\) of \(p\) with \(Q\ge u+2\) and put
\(m=Q-1,\ d=Q+1\). Use \(m\) coordinates \(x_i\) and two more
coordinates \(y,z\). The construction of
\cite[Prop.~3.1]{smooth} and \cite[Prop.~3.1]{count} is
\[
 \begin{aligned}
 A&=G\prod_{i=u+1}^{m}x_i+x_1^m,\\
 F_G&=yz A+y^{Q+1}+\sum_{i=1}^{m}x_i^{Q+1}-x_1z^Q .
 \end{aligned}                                                 \tag{26}
\]
The exponents in each term sum to \(d\). There is at least one
new \(x_i\). Also \(d\le u+p+2\).

\term{Coefficient identity over \(\Z\).} A term containing an
exponent \(Q\) or larger cannot contribute to (25). All \(M\)
factors must therefore supply \(yz A\). Reaching exponent \(M\)
on even one new \(x_i\) excludes every choice of \(x_1^m\).
Removing the common factors leaves exactly \(h_p(G)\).

\term{Smoothness in characteristic \(p\).} At a common zero of the
partials we have
\[
 zA+y^Q=0,\qquad yA=0,\qquad
 yz\,\partial_i A+x_i^Q-\one_{i=1}z^Q=0 .
\]
If \(y\ne0\), then \(A=0\) and the first equation is impossible.
Hence \(y=0\), all \(x_i\) for \(i>1\) vanish and \(x_1^Q=z^Q\).
In projective space \(x_1,z\ne0\). The padding product vanishes,
so \(zA=zx_1^m\ne0\), again impossible. This argument works in
every geometric fiber, including when some parameters vanish.

Being monic in \(y\) makes the homogeneous coordinate algebra free
over the remaining polynomial algebra. The family is flat, hence
smooth by the fiber test. Adjunction gives trivial canonical bundle.
The same cohomology sequence gives geometric connectedness, so
smoothness gives geometric integrality. The coefficient selection and
the geometric assertion have different characteristic requirements.

\leaf{product}{A product presentation in every characteristic}
For a degree-\(b\) form \(P\) in \(b\) letters \(w_j\) let
\(W=\prod_j w_j\). With \(M\) new variables set
\[
 G=-t_1^M P+\sum_{\ell=2}^M t_\ell^M W .
\]
Its degree and coordinate count are \(u=b+M\). Every tag \(t_\ell\)
must occur in exactly one chosen term of \(G^M\). Ordering those
terms gives
\[
               h_p(G)=-M!\,[W]P=[W]P\quad\text{in }\F_p.      \tag{27}
\]
The last equality is Wilson's theorem, including \(p=2\). The
first equality holds over the integers. This is the separate-tag
argument of \cite[Prop.~4.2, p.~10]{count}.

\term{Consistency by complementary subsets.}
Put \(t=\binom k2\), \(b=2tn\), and give each incidence \(i\in e\)
of a vertex and an edge of \(K_k\) a block
\(w_{ie1},\ldots,w_{ien}\). Use the homogeneous product
\[
 P=\prod_i\left(\sum_{a=1}^n\prod_{e\ni i}w_{iea}\right)
   \prod_{e=ij,\ i<j}
    \left(\sum_{a,c=1}^n Z_{e,a,c}
       \prod_{\ell\ne a}w_{ie\ell}
       \prod_{\ell\ne c}w_{je\ell}\right).                     \tag{28}
\]
Vertex factors supply degree \(2t\) altogether and edge factors
supply \(2t(n-1)\). On one incidence, the vertex picks a singleton
and the edge its proposed complement. The block is squarefree
exactly when the labels agree. For each vertex assignment there is
one compatible choice of all edge terms. Thus \([W]P=P_{k,2}(n)\)
over \(\Z\), with no division by a symmetry factor.

\term{Consequences.} Forming (28) directly takes \(O(tn^3)\) gates.
Equations (26)--(27) add \(O(d\log d)\) gates. The parameters enter
as input leaves. The formal scalar therefore has the lower bound
(13), over every fixed prime field too. With
\(k=\lfloor\ln n/\ln\ln n\rfloor\) it needs superpolynomial size
even in the length of this description. The parameter degree
\(t\) comes from expansion of (28).

\leaf{linear}{A sparse complete intersection at fixed prime}
Allowing independent linear equations changes which coefficients
can be kept affine. Here is an explicit instance of the mechanism
of \cite[Thm.~5.10, p.~23]{count}. Let \(U\) be an \(s\times s\) matrix of
parameters and \(L_i=\sum_j U_{ij}w_j\). Use (27) with
\[
              P=\prod_{i=1}^s L_i,\qquad W=\prod_j w_j .
\]
A term contributing to \(W\) chooses a bijection of rows with
columns. The scalar is consequently \(\Per_s(U)\).

\term{Moving the parameters.} Form (26), replacing just this
occurrence of \(\prod L_i\) by \(\prod v_i\) for \(s\) additional
coordinates. Denote the resulting sparse equation by \(F^*\).
Impose \(v_i-L_i=0\). Projection onto the old coordinates is an
isomorphism on the linear subspace, with inverse the graph of
\(L\). Thus the complete intersection in \(\mathbb P^{d+s-1}\)
is smooth with multidegree \((1^s,d)\) and has the same
trivialized cohomology line. The nonlinear row is independent of
\(U\). All parameters occur linearly in the other rows.

\term{Coefficient check.} The coefficient obtained by using the
product of the defining rows in (25) agrees literally. Every
\(v_i\) occurs with exponent at most \(M\) in \((F^*)^M\).
In characteristic \(p\), for \(0\le j\le M\),
\[
 [v_i^M](v_i-L_i)^M v_i^j
          =\binom Mj(-L_i)^j=L_i^j .
\]
Applying this once per row performs exactly the substitution.
Thus the Hasse scalar in this affine presentation is the formal
permanent with no undetermined factor.

For odd \(p\) the permanent lower bound \cite[Thm.~1.1]{circ} yields
superpolynomial arithmetic size. In characteristic two this particular
example is a determinant. Formula (28) works in characteristic two
because it enforces a separate agreement at each incidence.
With a single sparse hypersurface and fixed \(p\), the expansion
bound on p.~\pageref{hasse} still applies.

\leaf{sparse}{One exponent for each incidence}
We now keep a single sparse hypersurface. Label the vertices of a
graph by numbers \(0,\ldots,n-1\), with \(n\le p\). Give its
\(t\le M\) edges separate ordered pair tables. Assume \(t\ge1\),
no loops and no isolated vertices. At each vertex \(i\) cyclically
order its incidences and write \(e^-,e^+\) for neighbors of \(e\)
in that order. The order can depend on \(i\).

Use \(M\) tags \(z_e\) and \(2M\) further coordinates. For the
active edges these are \(y_{i,e}\) at their two ends. For each
unused tag take two private coordinates \(u_e,v_e\).
Write \(\epsilon_1=-1\), \(\epsilon_e=1\) otherwise. Sum the
following expressions to obtain \(G\), of degree \(3M\) in
\(3M\) variables,
\[
 \begin{aligned}
 &\epsilon_e z_e^M \sum_{a_i,a_j=0}^{n-1}
  Z_{e,a_i,a_j}\prod_{\ell\in\{i,j\}}
    y_{\ell,e}^{a_\ell}y_{\ell,e^-}^{\,M-a_\ell}
       &&(e=ij,\ 1\le e\le t),\\
 &z_e^M u_e^M v_e^M &&(t<e\le M).
 \end{aligned}                                                  \tag{29}
\]
\begin{center}
\begin{tikzpicture}
\foreach \x/\n/\lab in {0/l/{e^-},4/m/{e},8/r/{e^+}}{
 \node[fill=pale,draw=ink,rounded corners=2pt,minimum width=1.49cm,minimum height=.72cm] (\n) at (\x,0) {\(\lab\)};}
\draw[wire,->] (l)-- node[above]{\(y_{i,e^-}\)} (m);
\draw[wire,->] (m)-- node[above]{\(y_{i,e}\)} (r);
\draw[adv,->] (r.south) -- ++(0,-.52) -- node[below]{cyclic continuation at \(i\)} (0,-.88) -- (l.south);
\end{tikzpicture}
\end{center}
\figtext{The two ends of the second arrow contribute \(a_{i,e}\)
and \(M-a_{i,e^+}\) to one exponent. At a vertex of degree one
the arrow returns directly to its source.}

Tags select one term per edge. The exponent of \(y_{i,e}\) is
\(M+a_{i,e}-a_{i,e^+}\). It equals \(M\) precisely for equal
letters, as an equality of integers even when \(n=p\). Thus
one letter survives at each vertex. Orderings and the first sign
give the factor \(-M!\) again. Applying (26) with \(Q=3p\)
proves the sparse assertion for \(n\le p\).

\term{Arbitrary alphabets.} Put \(h=\max(1,\lceil\log_p n\rceil)\).
Use \(h\) copies of the incidence coordinates, one for each base-\(p\)
digit. In each summand keep one tag and one table entry. Multiply
the \(h\) incidence products with the corresponding digits as letters.
Repeat just the private factors at unused tags. Agreement holds
digit by digit. The form now has degree and coordinate count
\(u=(2h+1)M\), still with at most \(tn^2+M-t\) terms. Apply (26)
with \(d\le u+p+2\). \donepf

\leaf{sparsecost}{What grows with the prime}
Take \(n=p\), \(k=\lfloor\ln p\rfloor\) and the complete graph in
(29), for sufficiently large primes. The number of pairs of vertices
is at most \(p-1\). The input list of (26) has \(O(p+k^2p^2)\)
terms, and even writing out all exponent vectors takes only
polynomially many bits in \(p\). All nonconstant coefficients are
signed table variables. Let \(S_p\) be the degree-\(\binom k2\)
border cost of the Frobenius scalar in those variables.

\claim{Sparse lower bound.}{With a constant \(c'>0\) independent of
\(p\), for all large primes,
\[
  \ln(1+S_p)\ge c'\frac{(\ln p)^{3/2}}{(\ln\ln p)^{1/4}} .     \tag{30}
\]
For the integral coefficient (25) the analogous lower bound
holds over \(\mathbb Q\).}

\term{Proof.} Set disallowed entries to zero and keep increasing
pairs as in (12). This is a linear substitution, so it commutes
with taking the degree component and with specialization of
approximants. The result is \(L_{p,k}\). In (1) the smaller of
\(k\) and \(u/\sqrt{\ln u}\), with \(u=\log_2p\), has order
\(\ln p/\sqrt{\ln\ln p}\). This proves (30). Over the integers the
output of (25) is \(-M!P_{k,2}(p)\). Over \(\mathbb Q\) one more
operation removes that scalar. A circuit over \(\Z\) would also
be a circuit over \(\mathbb Q\). \donepf

For smaller growing \(k\) in (13) one gets the lower coefficient
\(1/2\) directly. The size comparison is to the sparse list. Over
\(\mathbb Q\) it concerns the coefficient operation alone.

\term{Exactly which polynomials occur?} In characteristic \(p\)
every polynomial of degree at most \(M\) is a scalar (25) with affine
coefficients. Write it as \(\sum_{a=1}^s\prod_{i=1}^{M}L_{ia}\)
with affine factors, padding monomials by ones. Take a star with
\(M\) leaves. Its center chooses \(a\), and table \(i\) gives
\(L_{ia}\) at leaf letter zero and zero otherwise. Apply the digit
construction to these \(Ms\) entries. This realizes even the zero
polynomial by a zero factor. Conversely the degree bound is necessary.
For the clique the advantage of (29) is avoiding the \(n^k\)
monomials of this direct expansion.

\note{For the two-letter triangle take tables \(\one_{a\le b}+eab\) on edges \(12,13,23\) numbered
\(e=0,1,2\). The eight assignments give total weight \(11\).
Expansion in \texttt{examples.py} gives \(1,2,1\) at \(p=2,3,5\)
from (28) and \(1\) in the sparse example at \(p=5\).
For \(p=5,\ n=6\) the two-digit construction has \(216\) distinct
output terms before reduction, each with coefficient \(-24\).}

\leaf{separation}{The exact cost of separating two balls}
Fix \(a,b\ge0\), \(m=a+b+1\). On the Boolean cube require value zero
at weight at most \(a\), and one at distance at most \(b\) from
the all-ones vector. Fewer than \(m\) coordinates make the balls
intersect. In characteristic \(p\) put
\[
 j_*=\max\{j:a+1\le j\le m,\quad p\nmid\tbinom{j-1}{a}\}.
\]
Give the \(n\ge m\) variables positive weights \(w_1\le\cdots\le w_n\).

\claim{Minimum weighted degree \cite[Thm.~1]{witt}.}{
Any separator costs at least
\(w_{m-j_*+1}+\cdots+w_m\), and the threshold on the first \(m\)
bits attains it. Here the cost of a polynomial is the maximum of
\(\sum_i w_i e_i\) over its monomials \(X^e\).}

\term{Upper bound.} Sum
\(\prod_{i\in S}X_i\prod_{i\in[m]\setminus S}(1-X_i)\)
over \(|S|\ge a+1\) in the first \(m\) coordinates. Each monomial
of size \(j\ge a+1\) has coefficient
\[
 \sum_{u=a+1}^{j}(-1)^{j-u}\binom ju
       =(-1)^{j-a-1}\binom{j-1}a .
\]
This proves the claimed cost and also explains its variation with
the prime.

\term{Lower bound.} Multilinearize and set the \(m-j_*\) cheapest
variables to zero. This spends that many errors on the second ball,
leaving \(b'=j_*-1-a\). On the remaining variables there are no
terms of degree at most \(a\) at zero, by evaluation on supports
of increasing sizes. The same holds for one minus the polynomial
at the other center through degree \(b'\). Its diagonal \(h(z)\)
therefore satisfies \(z^{a+1}\mid h\) and
\((1-z)^{b'+1}\mid 1-h\).

Homogenize \(1=h+(1-h)\) at \(z=X/(X+Y)\).
Then \((X+Y)^{\deg h}\in(X^{a+1},Y^{b'+1})\).
The power \(j_*-1\) is outside this ideal by its \(X^aY^{b'}\)
coefficient. Thus \(\deg h\ge j_*\), forcing a term on at least
\(j_*\) of the remaining variables. \donepf

\leaf{jets}{A sharp test for affine Hasse separators}
Thicken the Boolean point \(\alpha\) by requiring a prescribed
constant residue modulo
\[
      I_\alpha=((X_i-\alpha_i)^{Q_i}:1\le i\le n),
       \qquad Q_i=p^{r_i},\quad r_i\ge0.
\]
Use these conditions on both balls. This is a rectangular collection
of jets. It specifies individual orders in each coordinate.

\term{Exact reduction.} Uniquely write
\[
 F(X)=\sum_{0\le e_i<Q_i}X^e F_e(X_1^{Q_1},\ldots,X_n^{Q_n}).
\]
Modulo \(I_\alpha\), \(X_i^{Q_i}=\alpha_i\), and the displayed
\(X^e\) form a basis, by successive monic division. Thus \(F_0\)
must separate the ordinary balls. Conversely \(H(X_1^{Q_1},\ldots,
X_n^{Q_n})\) works for every ordinary separator \(H\).
For costs \(\rho_i\) the exact minimum is the preceding sum with
weights \(w_i=\rho_i Q_i\), sorted anew.

\claim{Affine criterion.}{For a single smooth hypersurface in the
coordinates of (25), with coefficients affine in the given \(X_i\)
and unrestricted ambient dimension, the Frobenius scalar can
separate these thickened balls exactly when \(m\le p-1\) and
at least \(m\) coordinates have \(Q_i=1\).}

\term{Proof.} Take \(\rho_i=1\). If \(m\ge p\) then \(j_*\ge p\),
using \(j=p\) for \(a<p\) and \(j=a+1\) otherwise. If \(m<p\)
then \(j_*=m\). Even one cost \(Q_i>1\) among the first \(m\)
brings the sum to at least \(p\). Apply the degree bound in (25).

For sufficiency use the \(m\) cheap bits in order. A path starts
in state zero. Edge \(i\) gives weight \(1-X_i\) to \(s\to s\)
and \(X_i\) to \(s\to\min(s+1,a+1)\), adding weights on coincident
moves. Keep only the prescribed initial state and final state
\(a+1\) by zeroing other entries at the ends. There are
\(a+2\le p\) states. The sum over paths is exactly the threshold
polynomial. Apply (29) to this path and then (26). The ignored
thick coordinates cannot affect its residues. \donepf

\term{Example.} For \(a=b=1\) over \(\F_2\), the ordinary
threshold has degree two since the cubic coefficient vanishes.
With orders \(1,1,2\) the minimum becomes \(1+2=3\). A separator is
\(X_1X_2+X_1X_3^2+X_2X_3^2\). In \(\F_5\), three unthickened
bits admit the affine construction. The script \texttt{examples.py}
checks this case and solves 54 small jet systems directly by
linear algebra on the Taylor coefficients.

\leaf{heights}{Which information survives Frobenius?}
Three uses of \(p\)-powers admit exact comparisons.

\term{A power of a polynomial.} In characteristic \(p\),
\[
 [T^{p^r}]\,f(X+Tv)^{p^r}=([T]f(X+Tv))^{p^r}.
\]
For \(r\ge1\) this follows term by term. Ordinary differentiation loses the
coefficient. Hasse differentiation retains its power. The argument
on pp.~\pageref{root}--\pageref{twocases} addresses the cost of
having these powers inside a circuit. Reading a coefficient does
not give a circuit for a formal \(p\)-th root.

\term{Two labels in Witt coordinates.} In the two-label model
of \cite[pp.~4--6, Thm.~2]{witt} let \(s\) be the Witt length,
\(A_j\) the maximum test weight in channel \(j\), \(C_j\) its
available weight and \(\rho_j\) its price. If two centers first
differ in slot \(r_j\), write \(P_j=p^{r_j}\). The theorem assumes
\(A_j<P_j\) on differing channels and separate solvability but
joint incompatibility of the linear probe constraints. A differing
channel is usable if \(C_j\ge s(A_j+P_j)\). With the two error
budgets \(a,b\), at least \(m\) such channels are necessary and
sufficient. The minimum weighted decoder degree is
\[
 s\left(\sum_j\rho_j A_j+\sum_{i=m-j_*+1}^{m}w_{(i)}\right),
 \qquad w_{(i)}\text{ the ordered usable }\rho_jP_j .
\]
The shared part is the threshold problem. The base charge for the
output tests and the eligibility restrictions are special to that
decoder.

\term{Height.} For a smooth degree-\(d\) hypersurface as on
p.~\pageref{stabilize}, \(d\ge4\), over \(\F_p\) with integral
lift, Stienstra's logarithm \cite[Thm.~1 and \S3.9]{stien}
has coefficient \(B_t/t\), where \(B_t=[(\prod x_i)^{t-1}]F^{t-1}\)
on the lift. Suppose it begins \(L(T)=T+(B_q/q)T^q+O(T^{q+1})\)
with \(q=p^h,\ v_p(B_q)=h-1\). Then \(L^{-1}(pL(T))\) has
coefficient \((p-p^q)B_q/q\) at \(T^q\), a unit. All earlier
coefficients vanish modulo \(p\), so multiplication by \(p\) first
has a nonzero term in degree \(p^h\). This defines height \(h\)
\cite[Prop.~2.1, Lemma~2.2]{smooth}. Knowing just \(B_p\bmod p=0\) gives no such
valuation or vanishing sequence.

\leaf{polar}{Four matrix arguments on six pair tables}
For \(f=\Per_4\) or \(\det_4\), take the coefficient of
\(t_1t_2t_3t_4\) in \(f(\sum_i t_i X_i)\). Its multilinear form is
\[
 T_4^\pm(X_1,\ldots,X_4)=
 \sum_{\rho,\sigma\in S_4}\chi_\pm(\rho)\chi_\pm(\sigma)
                  \prod_i X_i(\rho(i),\sigma(i)),
\]
where \(\chi_+=1\) and \(\chi_-=\mathrm{sgn}\). Indeed, choosing
one argument for each row orders the rows by \(\rho\), and the
column permutation in row order is \(\sigma\rho^{-1}\). On the
diagonal this gives \(4!f(X)\), zero in characteristics two and
three. The multilinear form still has \(576\) nonzero entries.

\term{Explicit restriction.} Give a site \(i\) the sixteen letters
\((r_i,c_i)\in[4]^2\). For each \(i<j\) use the pair factor
\[
 \begin{cases}
 0 & r_i=r_j\ \text{or}\ c_i=c_j,\\
 1 &\text{otherwise for the permanent},\\
 (-1)^{\one_{r_i>r_j}+\one_{c_i>c_j}}&
                          \text{otherwise for the determinant}.
 \end{cases}
\]
On each edge of \(1\to2\to3\to4\to1\), multiply this by
\(X_i(r_i,c_i)\) for its tail \(i\). Distinctness leaves precisely
two permutations. The parity of the total inversion count gives
the stated coefficient. This substitutes constants and signed
variables in \(P_{4,2}(16)\). It gives a smooth presentation by
(28) at every prime and a sparse affine one by (29) for \(p\ge17\).

\term{Which rank follows?} Suppose the resulting scalar is a limit
of sums of \(R\) products of four polynomials, each product having
one factor in each separate matrix. Taking the component of degree
one in each matrix replaces each factor by its linear part.
Thus \(R\) bounds the ordinary Segre border rank from above.
The projected Koszul bounds \cite[Thm.~1.1, p.~1]{polarref}, using
\cite[Prop.~5.1]{hoos}, force \(R\ge44\) in all characteristics and
\(R\ge52\) in characteristics \(0,2,3\) for the corresponding
multilinear form. These are bounds on separated products. The
pencil order in (24) measures another operation.

\leaf{actions}{The group is part of the invariant}
\term{Multiplicity.} Over \(\C\) take the orbit closures, under
linear changes of \(n^2\) variables, of \(\det_n\) and
\(z^{n-m}\Per_m\) with \(z\) independent. Denote the multiplicities
of \(S_\lambda\C^{n^2}\) in degree \(d\) of their coordinate rings
by \(K_n(\lambda)\) and \(q_{m,n}(\lambda)\), respectively.
Containment of the second closure in the first would induce a graded
surjection of rings in the opposite direction. Complete reducibility
gives \(q_{m,n}\le K_n\).

For \(m\ge2,\ n\ge m^{25}\), a strict reverse inequality at
\(\lambda\vdash nd\) requires, by \cite[Thm.~1.7, p.~8]{gct},
\[
 \begin{gathered}
 m\ge190,\quad d\ge m^{24}+1,\quad 52\le\ell(\lambda)\le m^2+1,\\
 \lambda_2\ge m^{23}+1,\qquad
 \lambda_{2j}\ge28-j\quad(1\le j\le26).
 \end{gathered}
\]
The tangent calculation on p.~\pageref{local} concerns an actual
pencil. It produces no such module or multiplicity comparison.

\term{Exterior powers.} For odd \(D\ge3\), put
\(V=\bigwedge^D\C^{2Dk}\). A volume form turns the exterior product
of \(2k\) members of \(V\) into an alternating form \(q_k\).
By \cite[Thm.~1]{wedge}, an \(\mathrm{SL}_n\)-invariant of degree
\(2nk\) on degree-\(D\) forms nonzero at \(\sum_{i=1}^n x_i^D\)
exists exactly when \(q_k^{\wedge n}\ne0\). For \(k=1\), a basis
wedge pairs only with its complement, up to sign. This is a
symplectic basis after rescaling, so precisely
\(n\le\binom{2D}D/2\) work.

\term{Independent groups.} For a clique with alphabet \(b\),
the space at each of \(r\) vertices has dimension \(b^{r-1}\).
The invariant of \book{IX.5.2, p.~586} is under independent special
linear groups, using \cite[Lemma~23]{clz} and
\cite[Lemma~4, Thm.~6]{kempf}. Already over \(\C\), scalar matrices
at one vertex force every positive invariant degree to be a multiple
of \(b^{r-1}\). Diagonal invariance alone does not test this condition.

\leaf{copies}{From an exact gate count to a volume}
For a Boolean circuit with \(B\) named inputs and one output,
delete unused gates. Write \(s\) for the remaining number, \(a\)
for their total input arity and \(b\) for the number of used
inputs. Replace every gate by its zero-one graph tensor and every
split by a binary tree of ternary equalities. Pin the output to
one. Determinism before pinning gives exactly one assignment
for each input, even over fields of positive characteristic.

The total use count is \(a+1\) on \(s+b\) used signals. The number
of copy tensors is \(c=a+1-s-b\). Including unused-input tensors
and the pin gives \(s+c+B-b+1\) vertices. Counting at the source
of each wire gives \(s+2c+B\) wires including exterior ones. Hence
\[
 V=3a-s+2B-4b+4 .
\]
This is the construction of \book{V.18.1, p.~406}, following
\cite{weis}. For \(b=B\) and exactly \(l\) binary gates and \(u\)
unary negations, \(V=5l+2u-2B+4\).

\term{An application with a three-unit interval.} Take a simple
theta graph on \(B\) vertices, three internally disjoint paths
between two hubs, with no four-cycle. Compute
\(\bigvee_{ij\in E}(x_i\land x_j)\) by normalized binary AND, OR
and unary NOT circuits. Write \(\tau\) for the vertex cover number.
All inputs are essential. Put \(S=|E|+\tau-1\). Theorems 1.1 and 1.2
of \cite{theta} give \(l\ge B+\tau-1\), \(l+u\ge S\), and a
monotone circuit with \(l=S\).

Since \(|E|=B+1\), the least volume for this conversion belongs to
\[
                 \{V_0-3,V_0-1,V_0\},\qquad V_0=5S-2B+4.
\]
Indeed only \(l=S-1\) can improve on \(V_0\), and then only
\(u=1,2\) work. For a cycle of length at least five the binary
bound already gives \(l\ge S\). Equality is attained by assigning
each edge to a cover endpoint and factoring at that endpoint.
Thus the least converted volume there is exactly \(V_0\).
The minimization is over the specified conversion, which need
not exhaust tensor representations.

\leaf{boundary}{What exponential tilting buys}
Let \(\calF\) have \(N\ge1\) distinct sets of size at most \(k\ge1\).
An \(r\)-sunflower has all pairwise intersections equal to its core,
and petals the parts outside it. Let \(r\ge3\). Suppose that for
every \(D\), every sunflower-free subfamily whose members all
contain \(D\) has at most \(U B^{k-|D|}\) members, \(U,B\ge1\). Retain elements
independently with probability \(\delta\in(0,1)\), forming \(W\).
Let \(\mathcal E\) mean no sunflower has all petals in \(W\).
There is no requirement on its core.

\term{Expose outside first.} Fix \(A\in\calF\). Revealing outside
\(A\) fixes \(Z=A\cup W\) and the number \(m(Z)\) of members
contained in \(Z\). On \(\mathcal E\), each class of candidates
with the same \(D=T\setminus W\) is sunflower-free, since \(D\)
would be in the core. Summing over \(D\subseteq A\setminus W\)
gives \(m(Z)\le UB^k s^{|A\setminus W|}\), \(s=1+1/B\).
Thus the conditional failure probability is at most \(C/m(Z)\),
where \(C=UB^k\max_{0\le d\le k}s^d\Pr(X\ge d)\) and
\(X\sim\mathrm{Bin}(k,1-\delta)\).
Multiply by \(\delta^{|A|}\) and average. The law of \(Z\) is
that of \(W\) conditional on containing \(A\). Summing over \(A\)
cancels \(m(Z)\) and gives \(N\delta^k\Pr(\mathcal E)\le C\).

\term{Tilt.} Put \(\theta=(B+1)(1-\delta)/(B+1-\delta)\) and
\(Y\sim\mathrm{Bin}(k,\theta)\). Then
\[
 \frac{s^d\Pr(X\ge d)}{(\delta+(1-\delta)s)^k}
 =\sum_{j\ge d}s^{d-j}\Pr(Y=j)
 \le (B+1)\max_j\Pr(Y=j).
\]
Fourier inversion bounds this atom by
\(\sqrt{\pi/(8k\theta(1-\theta))}\), using
\(\sin(|t|/2)\ge |t|/\pi\) for \(|t|\le\pi\) and integrating the
resulting Gaussian. For fixed \(B,\delta\) the saving over
\((U/N)((B+1-\delta)/\delta)^k\) is of order \(k^{-1/2}\)
\book{VI.4.1--2, pp.~416--417}.

\note{For a finite union-closed family with nonempty union, put
\(Z(a)=\sum_T\prod_{i\in T}a_i\). Differentiation gives the
tilted frequency \(a_i\partial_i\log Z\).
At \(a_i\ge e^{0.46370}\) for all \(i\), one frequency exceeds
\(0.50014\) \cite[Thm.~1.1]{tilt}. This uses closure under union.
The petal argument uses a link bound and control of the largest
tilted atom.}

\clearpage
\renewcommand{\running}{References}
\pdfbookmark[0]{References}{sources}
\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\hex}[1]{\href{https://hexagonmath.org/abs/#1}{Hexagon #1}}
\newcommand{\oa}[2]{OpenAI. \href{https://github.com/openai/math/tree/0a7d702ba75db81ba09de7600adeefcd637588c1/preprints/#2}{\emph{#1}}}
\newcommand{\pro}{GPT-6 Astra (OpenAI, ChatGPT Pro)}
\newcommand{\cx}{GPT-6.3 Astra (OpenAI, Codex, max)}
\newcommand{\op}{Claude Opus 5.5 (Anthropic, max)}
\newcommand{\neon}{Gemini 4 Neon (Google, extra high)}
\begingroup\linespread{1.055}\small
\renewcommand{\refname}{\sffamily\color{ink}References}

\endgroup
\end{document}